\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,xcolor}
\definecolor{ink}{HTML}{173955}
\usepackage[colorlinks=true,linkcolor=ink,urlcolor=ink,citecolor=ink]{hyperref}
\hypersetup{pdftitle={The Achar\textendash{}Henderson\textendash{}Juteau\textendash{}Riche Uniqueness Conjecture for Cuspidal Pairs}}
\newtheorem{thm}{Theorem}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\OO}{\mathcal O}
\newcommand{\IC}{\operatorname{IC}}
\newcommand{\N}{\mathcal N}
\newcommand{\eu}{\operatorname{eu}}
\newcommand{\pairR}{\mathsf R}
\newcommand{\pairA}{\mathsf A}
\newcommand{\pairB}{\mathsf B}
\newcommand{\pairZ}{\mathsf Z}
\newcommand{\pairT}{\mathsf T}
\title{\vspace{-1em}\bfseries The Achar--Henderson--Juteau--Riche\\Uniqueness Conjecture for Cuspidal Pairs}
\author{Dongzhe Zheng}
\date{}
\hypersetup{pdfauthor={Dongzhe Zheng}}
\begin{document}
\maketitle
\vspace{-1.55em}
\begin{abstract}
We prove the uniqueness conjecture of Achar, Henderson, Juteau and
Riche (2015) for the modular generalized Springer correspondence.
For a connected complex reductive group, the nilpotent orbit and
the central character determine a cuspidal pair up to isomorphism
over a field of positive characteristic that is big enough for the
group. For simply connected simple exceptional groups we determine
the cuspidal pairs at every bad prime. In type $E_8$ with coefficients of
characteristic two, the ten pairs are the constant systems on all
distinguished orbits except $E_8(b_6)$. We detect noncuspidal
systems by the Euler characteristics of their intersection complexes
on transverse slices. The classification also uses parabolic
restriction and computer calculations of ordinary Weyl group
characters on elliptic classes.
\end{abstract}

\section{Cuspidal pairs and induction}\label{sec:intro}
In type $E_8$ there are eleven distinguished nilpotent orbits.
With coefficients of characteristic two the generalized Springer
correspondence requires exactly ten cuspidal pairs
\cite[Table~1.1]{III}. At least one of the eleven orbits therefore
supports no cuspidal pair. To identify it one must know that no
orbit supports two, and the centre of $E_8$ cannot separate the
several local systems on one orbit.

In 1984 Lusztig \cite{Lu} organized the irreducible equivariant
local systems on nilpotent orbits into induction series. Each
series starts from a cuspidal pair on a Levi subgroup. The series
starting from a maximal torus is the ordinary Springer correspondence.
With modular coefficients, induction need no longer be semisimple.
Achar, Henderson, Juteau and Riche \cite{I,II,III} nevertheless
established the partition into series and parametrized each series
by the simple modules of a relative Weyl group. Once one knows
the cuspidal data in proper Levi subgroups, subtraction gives the
number of cuspidal pairs for the group itself. The count does not
determine which pairs are cuspidal.

A surface singularity of type $A_2$ rules out the constant system
on $E_8(b_6)$. On $E_8(a_6)$ we must separate the constant system
from a two-dimensional simple system. Our calculation in
Section~\ref{sec:a6} uses the \emph{integral} multiplier of a
restriction map in degree three to distinguish the two systems
in characteristic two.

Let $G$ be a connected complex reductive group with Lie algebra $\mathfrak g$ and nilpotent cone $\N_G\subset\mathfrak g$. We use the analytic topology and coefficients in a field $k$ of characteristic $\ell>0$. As in \cite[(1.4)]{III}, assume $k$ is big enough for $G$. This means that every simple equivariant local system on a nilpotent orbit in any Levi subgroup of $G$, including $G$ itself, is absolutely irreducible. There is no lower bound on $\ell$.

A \emph{pair} consists of a nilpotent orbit $\OO$ and a simple $G$-equivariant $k$-local system $\mathcal E$ on $\OO$. For $x\in\OO$ put $A_G(x)=G_x/G_x^\circ$, the component group of the stabilizer. The fibre $\mathcal E_x$ is a simple $kA_G(x)$-module. The centre $Z(G)$ acts on it through a character $\chi$, called the central character of the pair. Write $\IC(\OO,\mathcal E)$ for the middle extension of $\mathcal E[\dim\OO]$, extended by zero from $\overline{\OO}$ to $\N_G$.

For a parabolic subgroup with Levi factor $M$ and nilpotent radical of Lie algebra $\mathfrak u$, write
\[
   \N_G \xleftarrow{\ i\ } \N_M+\mathfrak u
       \xrightarrow{\ q\ } \N_M
\]
for inclusion and projection. A pair is \emph{cuspidal} if each proper parabolic restriction $q_!i^*\IC(\OO,\mathcal E)$ vanishes, with derived functors understood. This is the restriction convention of \cite{II,III}. The orbit is \emph{distinguished} if it misses the Lie algebra of every proper Levi subgroup. In a semisimple group the simultaneous stabilizer of an $\mathfrak{sl}_2$-triple through a distinguished element is finite and identifies with $A_G(x)$.

\begin{thm}[Conjecture 6.9 of Achar--Henderson--Juteau--Riche \cite{III}]\label{main}
Let $G$ be a connected complex reductive group and let $k$ be a
field of characteristic $\ell>0$ that is big enough for $G$. Then
each nilpotent orbit supports at most one cuspidal pair with a
given central character.
\end{thm}

We use the Bala--Carter labels of \cite[Appendix~A]{III}. A bad prime is a prime dividing a coefficient of the highest root of some simple factor. In the labels $G(a_i)$ or $G(b_i)$ the letter $G$ denotes the ambient Dynkin type. Thus $a_1$ in the $E_8$ row abbreviates $E_8(a_1)$. For a symmetric group the sign and trivial characters are written separately only when they are distinct over $k$.

\begin{thm}\label{badlist}
For simply connected simple exceptional groups at bad primes,
over a field big enough for the group, the following
are all the cuspidal pairs. In the table, $r$ denotes the regular orbit,
$\mathcal D$ the set of distinguished orbits and $a_i,b_i$ omit the ambient type.
Use the indicated central character on every entry of its row,
and the trivial local system on the remaining component group unless
a superscript $-$ specifies its sign character.
\end{thm}
\begin{center}\small
\begin{tabular}{cccll}\toprule
Group&$\ell$&Centre character&Orbits with systems&Count\\\midrule
$G_2$&2&1&$r,a_1$&2\\
     &3&1&$r,a_1^-$&2\\
$F_4$&2&1&$\mathcal D$&4\\
     &3&1&$r,a_1,a_3^-$&3\\
$E_6$&2&1&$\varnothing$&0\\
     &2&$\chi\ne1$&$r,a_3$&2 per $\chi$\\
     &3&1&$r,a_1,a_3^-$&3\\
$E_7$&2&1&$\mathcal D$&6\\
     &3&1&$\varnothing$&0\\
     &3&$\chi\ne1$&$r,a_2,a_5^-$&3\\
$E_8$&2&1&$\mathcal D\setminus\{b_6\}$&10\\
     &3&1&$r,a_1,a_2,a_3^-,a_4^-,a_5^-,b_6^-,a_7^-$&8\\
     &5&1&$r,a_1,a_3^-,b_5^-,a_7^-$&5\\\bottomrule
\end{tabular}
\end{center}

The counts, the $G_2$ rows, the $E_6$ row at three and the empty rows
are from \cite[Table~1.1 and \S6.4]{III}.
The same source already identifies some individual pairs in the
other rows. We prove uniqueness in Sections~\ref{sec:surface}--\ref{sec:two}
without using the character calculations. We then determine which of
the remaining candidates account for the known counts.
In the second part of the paper, we distinguish candidate composition factors by restricting to a regular Levi orbit and computing their multiplicities in the full induction. A virtual character supported on elliptic classes of order divisible by $\ell$ supplies a further constraint. We call an element of a Weyl group elliptic if it fixes no nonzero vector of its reflection representation.

\paragraph{Notation.}
The symbol $\chi$ denotes a central character and $\eu$ an
integer Euler characteristic. We identify a pair with its simple
perverse sheaf when no coefficient change is involved. We write
$M,L$ for Levi subgroups, $W$ for the Weyl group of $G$, and $H_M$
for $N_G(M)/M$. The sign character of a symmetric group is
$\varepsilon$. We abbreviate orbit labels only within a fixed
ambient type.

\subsection{Reduction to distinguished exceptional orbits}
We may extend the coefficient field to its algebraic closure. Absolute irreducibility and base change for Hom between finite group modules preserve both simplicity and distinctness. Middle extension and restriction commute with this flat extension. By the reductions in \cite[\S5.3]{II} we may take $G$ simply connected and simple. Quotienting by the connected centre leaves the equivariant local systems unchanged. Passing to a simply connected cover inflates the representations along surjections of component groups, preserving equality of central characters. Cuspidality is unchanged since the underlying geometric restriction functors are unchanged. For a product the simple systems and the restriction functors factor.

Cuspidal pairs have distinguished support by \cite[Prop.~2.6]{II}. For classical groups the result follows from \cite[\S\S6--8]{II}. For good primes and characteristic zero, and for $G_2,E_6$, use \cite[Thm.~1.5 and \S6.4]{III} and the ordinary classification. By \cite[Table~1.1 and Appendix A]{III}, it suffices to consider
\[
    (F_4,2),(F_4,3),\quad(E_7,2),(E_7,3,\chi\ne1),
    \quad(E_8,2),(E_8,3),(E_8,5).
\]
In these cases, apart from orbits with at most one local system for a fixed central character, the component groups modulo centre are as follows. Orbit labels abbreviate the ambient type.
\begin{center}\small
\begin{tabular}{lll}\toprule
Type&Orbits&Component groups modulo centre\\\midrule
$F_4$&$a_1,a_2,a_3$&$S_2,S_2,S_4$\\
$E_7$&$a_3,a_4,a_5$&$S_2,S_2,S_3$\\
$E_8$&$a_3,a_4,b_4,a_5$&$S_2,S_2,S_2,S_2$\\
&$b_5,a_6,b_6,a_7$&$S_3,S_3,S_3,S_5$\\\bottomrule
\end{tabular}
\end{center}
For $E_7$ the groups in question before taking the quotient are the displayed groups times the centre. For $F_4$ in characteristic three, the known regular pair and the sign pair on $a_3$ already account for two of the three cuspidal pairs. Thus once we establish uniqueness on $a_3$, a second pair on $a_1$ or $a_2$ is impossible. In characteristic two $S_2$ has just one simple module.

\section{Restrictions detected on transverse surfaces}\label{sec:surface}

\begin{lemma}\label{vanish}
For a cuspidal simple perverse sheaf $P$ and any nondistinguished nilpotent $x$ the stalk Euler characteristic $\eu(P_x)=\sum_j(-1)^j\dim_k H^j(P_x)$ is zero.
\end{lemma}
\begin{proof}
Choose a proper Levi containing $x$, cut out by a cocharacter, and write $\mathfrak u$ for the sum of the positive weight spaces. By base change for $q_!$, the stalk at $x$ of the restriction
$q_!i^*P$ is $R\Gamma_c(x+\mathfrak u,P)$, which vanishes.
To compute its Euler characteristic, let $\varphi(y)$ be the
alternating sum of the dimensions of the stalk cohomology of $P$ at
$y$. Additivity on a finite constructible stratification gives
\[
       0=\eu_c(x+\mathfrak u,P)
        =\int_{x+\mathfrak u}\varphi\,d\eu_c .
\]
Choose weight coordinates for the cocharacter on $\mathfrak u$.
In the stratum on which the first nonzero coordinate is the $j$th,
projection to that coordinate has base $\mathbb C^\times$.
The cocharacter acts by a positive power on this coordinate, hence
transitively on the base. Since equivariance preserves $\varphi$,
the Euler integral along the fibres is constant.
Each stratum contributes zero because $\eu_c(\mathbb C^\times)=0$.
The remaining term is $\varphi(x)$.
\end{proof}

For the local calculation we use unshifted IC on a transverse slice, with the local system in degree zero. All orbit dimensions are even, so this does not alter our Euler numbers. For the surface $\mathbb C^2/C_m$ of type $A_{m-1}$, where $C_m$ is cyclic of order $m$ and acts with weights $(1,-1)$, only the cohomology in degrees zero and one of the punctured surface enters. Its universal cover retracts to $S^3$. Thus a top local system with monodromy module $M$ has stalk Euler number
\[
                \dim M^{C_m}-\dim H^1(C_m,M).
\]
To see both the truncation and the coefficient dependence,
let $j$ be the inclusion of the punctured surface. In the unshifted
normalization the middle extension is $\tau_{\le1}Rj_*M$.
The universal cover is simply connected, so in degrees zero and
one we obtain the group cohomology of $C_m$. Write $s$ for a
generator. The periodic resolution gives
\[
 H^0=\ker(s-1),\qquad
 H^1=\ker(1+s+\cdots+s^{m-1})/(s-1)M.
\]
For $m=2$ and $\ell$ odd the Euler number is the dimension of the
$+1$ eigenspace. For $m=\ell=2$, set $N=s-1$. Then $N^2=0$ and
the Euler number is $\dim\ker N-\dim(\ker N/\operatorname{im}N)
=\operatorname{rank}N$. Thus the same vanishing forces $s=-I$
in odd characteristic and $s=I$ in characteristic two.

\begin{prop}[Surface tests]\label{surfaces}
For each top orbit in the following table and each fixed central
character $\chi$, at most one simple system has zero stalk Euler
number at the indicated bottom orbit. In odd characteristic the
system is the sign character of the symmetric group factor tensored
with $\chi$. In characteristic two it is the constant system.
In type $E_7$ we choose the splitting of the component group by
lifting a transposition to the involution from the slice, as in the
proof. Entries in the same row are matched in order.
\begin{center}\small
\begin{tabular}{llll}\toprule
Type&Top&Bottom&Added orbit\\\midrule
$F_4$&$a_3$&$C_3(a_1)$&$A_1$\\
$E_7$&$a_3,a_4,a_5$&$D_6,D_6(a_1),D_6(a_2)$&$A_1$\\
$E_8$&$a_3,b_4,b_5,a_7$&$E_7,E_7(a_1),E_7(a_2),E_7(a_5)$&$A_1$\\
$E_8$&$a_5$&$D_7$&$2A_1$\\
$E_8$&$b_6$&$A_7$&$4A_1$\\\bottomrule
\end{tabular}
\end{center}

\end{prop}
\begin{proof}
These transverse $A_1$ surfaces are given by
\cite[Tables~1,6,9,10]{FJLS}. The bottom orbits are nondistinguished,
so Lemma~\ref{vanish} makes the vanishing necessary for cuspidality.
A triple $(x,h,f)$ means an $\mathfrak{sl}_2$-triple with nilpotent element $x$. The last column gives the orbit of a second triple commuting with the triple of the bottom orbit. Adding this second triple to the bottom one gives a triple for the top orbit. Let $\varphi:\mathrm{SL}_2\to G$ integrate the second triple. Each indicated slice is the translate of the nilpotent cone of this $\mathfrak{sl}_2$. In the regular orbit of $\mathrm{SL}_2$ a path from $I$ to $-I$
represents the generator. Thus the generator acts through
$s=\varphi(-I)$ in the top component group. This element centralizes the sum triple, so it may be tested inside $G$ itself.
\begin{itemize}
\item For $F_4(a_3)$ and $E_8(a_7)$ apply Lemma~\ref{vanish} in characteristic zero to the known cuspidal sign systems (see also the good-prime rows of \cite[Appendix A]{III}). The involution must be odd. In $S_4$ or $S_5$ this makes it a transposition.
\item For the remaining root $\mathrm{SL}_2$ entries, a neighbouring root pairs to $-1$ with the coroot. Thus $s$ is
noncentral and maps to a transposition in the indicated $S_2$ or
$S_3$ modulo the centre. In type $E_7$ start with any direct product
splitting. If necessary, twist it by the sign homomorphism to
$Z(G)\simeq C_2$ so that the transposition lifts to $s$. On $a_5$
the known cuspidal system $\varepsilon\times\chi$ for $\ell=3$ and
$\chi\ne1$ in \cite[Table~A.15]{III} has $s$ acting by $-1$,
so our description agrees there with that labelling.
\item At $E_8(a_5)$ the diagonal cocharacter of the added $2A_1$
is a sum of two orthogonal coroots. Its squared norm is four
when roots have squared norm two. Since the cocharacter lattice
of $E_8$ is even, the sum cannot be twice a lattice vector.
Consequently $s\ne1$ in $S_2$.
\item For the bottom $A_7$ in $E_8$, delete node 2 in Bourbaki numbering. Denote the fundamental coweight dual to the second simple root by $\omega_2^\vee$. The triple of the bottom orbit is principal in this Levi. Its connected triple centralizer has type $A_1$. The diagonal element of the added triple can therefore be taken on the central line of the Levi, and is an integral multiple of $\omega_2^\vee$. With squared root length two, the squared norm for type $4A_1$ is eight by four orthogonal roots. Also $(\omega_2^\vee,\omega_2^\vee)=\det(A_7)/\det(E_8)=8$. Thus this cocharacter is primitive, and $s\ne1$.
\end{itemize}
The element $s$ is a transposition in the specified factor.
All its conjugates act by the same scalar, $-1$ in odd
characteristic and $1$ in characteristic two, for any system
passing the test. Transpositions generate the symmetric group.
The central character now determines the whole representation,
and the indicated line has zero Euler number by the calculation
above. At two all the central characters here are trivial.
\end{proof}

The degeneration $E_8(a_6)>D_7(a_1)$ has transverse type $C_2$,
with underlying surface $A_3$ \cite[pp.~40,54]{FJLS}. For $\ell$
odd the local group $C_4$ has vanishing $H^1$. Its image in $S_3$
has order at most two, so only the sign system could pass the
test. At two the action of a generator satisfies $s^2=1$,
so $1+s+s^2+s^3=0$. Now $H^1(C_4,M)=M/(s-1)M$ has the
same dimension as $\ker(s-1)$ for either simple $S_3$-module.
The surface test therefore leaves both possibilities.
The remaining comparisons are $E_8(a_4)$ for $\ell=3,5$ and
$E_8(a_6)$ for $\ell=2$.

\section{A four-dimensional slice for \texorpdfstring{$E_8(a_4)$}{E8(a4)}}\label{sec:fourfold}

\begin{prop}\label{a4}
Let $G$ have type $E_8$, $\OO=E_8(a_4)$ and $x$ belong to $E_7(a_1)$.
Over a field $k$ of odd characteristic the stalk of $\IC(\OO,k)$ at $x$ has positive Euler characteristic. Thus the trivial local system cannot be cuspidal on this orbit.
\end{prop}

\begin{proof}
We establish nondegeneracy of the middle intersection pairing
over $k$ by computing it from eight torus fixed points.
\paragraph{The resolution.}
In Bourbaki numbering the weighted diagram is $20020202$ \cite[table for $E_8$]{Adams}. Thus the orbit is even with zero simple roots
$J=\{2,3,5,7\}$ of type $4A_1$. Let $P$ be the standard parabolic with Levi roots generated by $J$.
The Jacobson--Morozov resolution is the cotangent map
$
             T^*(G/P)\to \overline\OO.
$
The space of weights at least two is exactly the nilpotent radical. The $P$-orbit of a representative is dense in the radical by the $\mathfrak{sl}_2$ decomposition, and its full centralizer preserves the canonical weight filtration, hence lies in $P$.

Realize $x$ as a subregular element in the $E_7$ centralizing a root $\mathrm{SL}_2$. Choose a triple $(x,h,f)$ in this $E_7$. Write $\theta$ for the root defining this $\mathrm{SL}_2$, $T$ for its diagonal torus with cocharacter $\theta^\vee$, and $L=C_G(T)$ for its torus centralizer, of derived type $E_7$. Put $\mathfrak l=\operatorname{Lie}(L)$ and $\mathfrak g^f=\ker(\operatorname{ad} f)$. Write $X=\overline\OO\cap(x+\mathfrak g^f)$ and $Y$ for the inverse image. We have a projective map
$\pi:Y\to X$ with $Y$ smooth symplectic of dimension four.
At the central fibre this follows by taking the symplectic orthogonal of the image of $[\mathfrak g,f]$ under the infinitesimal action, using nondegeneracy of $(a,b)\mapsto (x,[a,b])$ on $[\mathfrak g,f]$ from the triple decomposition. Transversality and nondegeneracy extend by the contracting Kazhdan action and properness. Here the Kazhdan action on the slice is $\mathrm{Kaz}(s)y=s^2\operatorname{Ad}(h_0(s)^{-1})y$, where $h_0$ is the cocharacter of the triple with derivative $h$. It lifts to the cotangent bundle by the action on the flag and scalar multiplication on the cotangent fibres. For the dimension use the two surface steps in \cite[diagram for $E_8$, p.~54, Tables~9,11]{FJLS}.

The only intermediate orbit is $E_8(b_4)$. Its transverse surface in $\overline\OO$ has type $C_4$, that is, underlying Kleinian singularity $D_5$ \cite[Table~11]{FJLS}. No other strata occur off the vertex by contraction and transversality. The link of $D_5$ is a spherical space form with first homology of
order four. Thus $X^\circ=X\setminus\{x\}$ is an oriented
$k$-homology manifold. This works even in characteristic three although three divides the order of the binary group.

\paragraph{Eight fixed points.}
The $T$-fixed locus in $X$ consists only of $x$. In $\mathfrak l$ a nilpotent in this slice can only be $x$ or be regular in the $E_7$ factor, by the subregular slice description. The latter orbit $E_7$ is not in $\overline\OO$ \cite[p.~54]{FJLS}.

Let $W$ be the Weyl group of $G$, $W_L$ the subgroup for $L$, and $W_J$ the subgroup generated by the simple reflections at $J$. The fixed flag components in $G/P$ are indexed by
$W_L\backslash W/W_J$, equivalently by $W_J$-orbits of roots $\delta=w^{-1}\theta$. On that component a flag $Q$ lies over $x$ just when $x$ is in the nilradical of $Q\cap L$. Its Levi roots are the roots in $J$ orthogonal to $\delta$ and their negatives, transported by $w$. There can be at most one positive such root since $x$ is subregular (compare cotangent dimensions). For exactly one such root the partial cotangent map for $L$ has subregular Richardson orbit by dimension. Above it the map has finite fibres. The preimage is an irreducible open set and hence one $L$-orbit. The components of the stabilizer of $x$ in the simply connected $E_7$ come from its centre \cite[Appendix A.4]{III}, acting trivially on the flags, so the fibre is a single flag.

In the standard Euclidean realization of $E_8$ with orthonormal basis $e_1,\ldots,e_8$, the four mutually orthogonal simple roots of $J$ are
\[
 e_1+e_2,\quad e_2-e_1,\quad e_4-e_3,\quad e_6-e_5.
\]
Take the orthogonal basis $\beta_1,\ldots,\beta_4$ of $J^\perp$ given by
$e_3+e_4,e_5+e_6,e_7+e_8,e_7-e_8$.
A root of $E_8$ is either a signed pair $\pm e_i\pm e_j$ with $i\ne j$ or a vector $\frac12\sum_i\epsilon_i e_i$ with $\epsilon_i\in\{1,-1\}$ and $\prod_i\epsilon_i=1$.
None has four nonzero pairings with $J$. To have three, a signed pair must use one index in $\{1,2\}$ and one in $\{3,4,5,6\}$.
For a half sign vector both the $(3,4)$ and $(5,6)$ signs must be opposite.
The projections to $J^\perp$ are precisely $\pm\beta_i/2$, and choices with the same projection are related by the four sign changes in $W_J$. This proves the count.

At every fixed point the tangent weights of $Y$ are $1,-1,2,-2$.
The cotangent flag space contributes precisely one pair $\pm2$, because $\theta$ is not a Levi root of the flag and only $\pm\theta$ have these weights in $\mathfrak g$. They survive the transversal cut since the two root lines commute with the triple. The remaining two weights are nonzero and paired by the symplectic form.

\paragraph{Restriction and the compact pairing.}
The resolution $Y$ is connected. The orbit closure is normal \cite[\S10.2]{FJLS}, so the central fibre is connected by Stein factorization and every component of $Y$ meets it by contraction. Use the one-parameter subgroup
$\lambda(s)=\mathrm{Kaz}(s)^m\theta^\vee(s)$ for $m\ge 3$.
The affine base contracts since the weights on the ambient affine slice for the Kazhdan action are at least two and the $T$-weights have absolute value at most two.

The fixed set upstairs is projective, contained in the central fibre, and preserved by $T$. Each connected component therefore contains a $T$-fixed point. Conversely the commuting Kazhdan action fixes the eight $T$-fixed points, and every tangent weight there for $\lambda$ is $ma+b$ with $a$ integral and $b\in\{\pm1,\pm2\}$, hence nonzero. By smoothness the fixed locus consists of precisely those eight points. Properness gives limits at zero.

The Bia\l{}ynicki-Birula paving \cite[\S1.2]{HRV} then gives even cohomology of total dimension eight, both with compact and with ordinary supports.

Ordinary cohomology vanishes above degree four because $Y$ has the cohomology of the projective central fibre by proper base change and contraction, and this fibre has dimension at most two by semismallness of the cotangent map. For the latter, the fibre square is a union of conormal bundles to the finitely many orbits on $(G/P)^2$, up to a sign in the second coordinate.

Write $H^*(BT;k)=k[t]$, $\deg t=2$. Both equivariant cohomologies are free of rank eight and reduce modulo $t$ to their ordinary versions by evenness. Compact supports here are in the fibre direction of the Borel construction. The compactly supported equivariant Thom class of a fixed point restricts to $4t^4$ there and zero elsewhere. This is unchanged upon forgetting supports. For either convention restriction is therefore surjective after inverting $t$, hence an isomorphism by equal ranks, and injective before localization. The integral of each compact Thom class is one. Expanding in these eight classes over $k(t)$ gives the localization formula over $k$.

Divide restrictions in degree $2i$ by $t^i$ and view them as vectors in $k^8$. The degree-two ordinary-support space contains the constants from $t$, and four independent antisymmetric vectors. The homogeneous line bundles of characters $\beta_i$ restrict with weights
$(\beta_i,\pm\beta_j/2)=\pm\delta_{ij}$ up to a common sign convention. These five vectors span that space $B$. To see this, the Weyl involution of the root $\mathrm{SL}_2$ exchanges opposite points and negates $t$. It acts trivially on nonequivariant cohomology by connectedness of $\mathrm{SL}_2$. By evenness we have an exact sequence
$0\to k t\to H_T^2(Y;k)\to H^2(Y;k)\to0$.
Averaging any lift of a degree-two class gives an invariant lift, hence an antisymmetric weight vector. Thus $b_2=4$, $b_4=3$.

The compact degree-four equivariant classes restrict to the orthogonal complement of $B$. The equivariant integral against any degree-two class is zero for degree reasons. The tangent Euler class at each point is $4t^4$, so localization gives the ordinary dot product up to a common invertible scalar and power of $t$. The dimension of this compact degree-four space is three by duality, giving equality. The Gram matrix on $B$ is
\[
                       \operatorname{diag}(8,2,2,2,2).
\]
Consequently forgetting supports induces an isomorphism $H_c^4(Y;k)\to H^4(Y;k)$. In fact reduction of the degree-four restrictions modulo $t$ on the target is quotient by $B$, and the source has no lower-degree classes. If $p_i$ indicates the $i$-th opposite pair, the compact classes with normalized restrictions $p_i-p_4$ for $1\le i\le3$ have intersection matrix $((\delta_{ij}+1)/2)_{ij}$ by localization, of determinant $1/2$.

\paragraph{Return to the stalk.}
Put $D=\pi^{-1}(x)$. The map $H_D^i(Y)\to H_c^i(Y)$ is an isomorphism by duality from $H^*(Y)\simeq H^*(D)$. The exact sequence for supports gives
$H^1(Y\setminus D;k)=H^3(Y\setminus D;k)=0$, using the middle isomorphism just proved.
The proper degree-one map $Y\setminus D\to X^\circ$ induces an injection in cohomology by duality on oriented homology manifolds (pair with compact supports and use the projection formula). Hence the same odd groups vanish on $X^\circ$. The unshifted local IC at the vertex is the cohomology of $X^\circ$ in degrees zero through three by conical contraction and middle truncation. Its Euler characteristic is positive since degree zero survives. All shifts back to the orbit are even. This proves the proposition.
\end{proof}

\section{The two-dimensional simple at \texorpdfstring{$E_8(a_6)$}{E8(a6)}}\label{sec:a6}

Let $U$ be the two-dimensional simple module in characteristic two
for the component group $S_3$ of $E_8(a_6)$.
\begin{prop}\label{a6}
The stalk Euler characteristic of $\IC(E_8(a_6),U)$ on $E_7(a_3)$ is one.
\end{prop}

We give two proofs. The geometric one is used in the proof of
Theorem~\ref{main}, and the second uses character tables
(Section~\ref{sec:a6characters}).

\subsection{The slice and its local system}

We compute the stalk at $E_7(a_3)$ in a slice through $D_6$.
To obtain the equivariant slice description of
\cite[Table~13]{FJLS}, realize
$\mathfrak g=\mathfrak e_8$ as $\mathfrak{so}_{16}$ plus a half-spin module
using its roots $\pm e_i\pm e_j$ and the even half-sign vectors. Decompose
the orthogonal space as $W\oplus Q$ in dimensions eleven and five.
For the two orthogonal Lie algebras we have
\[
 \mathfrak g=\wedge^2W\oplus\wedge^2 Q\oplus(W\otimes Q)
                 \oplus(\mathrm{Spin}_{11}^{\rm mod}\otimes\mathrm{Spin}_5^{\rm mod}),
\]
where the last two symbols denote the spin modules in dimensions $32$ and $4$, respectively. This restriction
also follows by taking the two sets of half-sign weights.
Use a principal triple $\mathfrak s=(d,h,f)$ in $\mathfrak{so}(W)$.
The element $d$ has type $D_6$ since adjoining a trivial line
gives the partition
$(11,1)$ in a $D_6$ Levi. With $V_m$ denoting an irreducible of highest
weight $m$, we have
\[
 W=V_{10},\qquad
 \wedge^2W=V_{18}\oplus V_{14}\oplus V_{10}\oplus V_6\oplus V_2,\qquad
 \mathrm{Spin}_{11}^{\rm mod}=V_{15}\oplus V_9\oplus V_5.
\]
For the last formula expand $\prod_{i=1}^5(t^i+t^{-i})$.
In particular $H=C_G(\mathfrak s)^\circ$ has Lie algebra
$\mathfrak h_0=\mathfrak{so}(Q)$ and is simply connected because
the central involution $z$ of its simply connected cover acts nontrivially on
the spin module.

If $d_0$ is principal in $\mathfrak h_0$, then $d+d_0$ has type
$E_8(a_6)$. The diagonal triple has coordinates
$(0,2,2,4,4,6,8,10)$. Reflect in $\tfrac12(1,-1,-1,-1,-1,-1,-1,1)$
and reorder by the $D_8$ Weyl group to obtain
$(0,0,2,2,2,4,4,14)$, of weighted diagram $00020020$
\cite[p.~5]{Adams}. For this triple $Q=V_4$ and its spin module is $V_3$.
The four summands in the decomposition of $\mathfrak g$ have respectively
$5,2,5,12$ simple constituents, none trivial, and the maximum highest
weight is $18$.

We claim that the reduced Slodowy slice
$S=(d+\mathfrak g^f)\cap\overline{E_8(a_6)}$ equals $d+\N(\mathfrak h_0)$.
It contains the latter by $H$-invariance and has pure dimension
$(5+10+5+12)-(5+2+5+12)=8$ by transversality.
To compute its tangent space, put $D=\operatorname{ad}d$,
$F=\operatorname{ad}f$, and choose a Hermitian metric with $F=D^*$.
Every $y$ in the closure satisfies $(\operatorname{ad}y)^{19}=0$.
For $u\in T_d S$ the operator $A=\operatorname{ad}u$ commutes with $F$.
Take $b$ lowest in $V_{18}\subset\wedge^2W$ and $v=D^{18}b\ne0$.
Then $D^jb=c_j F^{18-j}v$ with $c_j>0$ and $c_{18}=1$.
Differentiating the nilpotence identity gives
\[
 0=\sum_{j=0}^{18}D^{18-j} A D^j b
   =\left(\sum_{j=0}^{18}c_j D^{18-j}F^{18-j}\right)Av .
\]
The parentheses are positive definite because they contain the identity.
Hence $A$ kills $v$ and therefore all $V_{18}$. Its bracket with itself
spans a submodule containing $\mathfrak s$. The Killing pairing with
$\mathfrak s$ is nonzero by invariance and nondegeneracy on $V_{18}$,
and $V_2$ has multiplicity one in $\wedge^2W$.
Thus $u\in\mathfrak h_0$.

The projection of $S-d$ to $\mathfrak h_0$ is now a closed immersion.
Its coordinate functions span the cotangent space at zero,
so generate the ring by induction on the positive Kazhdan degrees.
Each component of its image is conical, $H$-stable and eight-dimensional.
The nonregular locus in $\mathfrak h_0$ has dimension at most seven.
A nonzero singular semisimple part varies along a root wall. Its
centralizer has dimension four, so its orbit has dimension six,
and only zero nilpotent part in this centralizer gives a nonregular sum. For zero
semisimple part this follows from the dimensions of nilpotent orbits.
The cone on a regular nonnilpotent orbit has dimension nine, so every
component is the nilcone. Since $S$ already contains $d+\N(\mathfrak h_0)$,
this proves the claim.

The intersection with the open $E_8(a_6)$ stratum is smooth by transversality, hence contained in the regular orbit, the smooth locus of the rank-two nilcone. Density and $H$-transitivity give equality. The minimal nonzero orbit goes to $E_7(a_3)$ by \cite[Table~9]{FJLS} (the $D_6<E_7(a_3)$ row). For $y$ in the regular orbit, $z$ fixes $d+y$ and has nontrivial image in $A_G(d+y)$ since the connected stabilizer is unipotent on a
distinguished orbit. A path to $z$ in $H$ acts on $y$ to give the generator of the fundamental group of the regular orbit and maps to a transposition in $S_3$. Hence $U$ pulls back to the regular module $k[C_2]$ of the group of order two. Here and below a subscript on a cyclic group denotes its order. Smooth pullback along the action map from the group times the Slodowy slice commutes with middle extension up to shift, also for nonsimple restrictions of local systems. The removed orbit directions have even dimension. It remains to compute the IC of this local system on the rank-two nilcone at a minimal nonzero element.

\subsection{The punctured slice in the symplectic nilcone}
Let $V=\mathbb C^4$ with symplectic form $\omega$, and choose $e,f\in V$ with $\omega(e,f)=1$. Let $a$ send $f$ to $e$ and kill $e^\perp$. The opposite element $a^-$ sends $e$ to $f$ and kills $f^\perp$. Let $X$ be the four-dimensional Slodowy slice at $a$ inside the nilcone of $\mathfrak{sp}(V)$. Put
\[
    X^*=X\setminus\{a\},\qquad j:R=X\cap\OO_{\rm reg}\hookrightarrow X^*,
    \qquad Y=X^*\setminus R .
\]
The stratum $Y$ is a punctured $A_1$ surface. The subregular closure is the square-zero locus. In the slice $xf=e$, so $x^2=0$ forces $xe=0$ and reduces on $\langle e,f\rangle^\perp$ to the two-dimensional symplectic nilcone.

For $M=k$ and $M=k[C_2]$, respectively, we claim that
\begin{equation}\label{coh}
 \left(\dim H^i(R;M)\right)_{i=0}^3=(1,1,1,1),\qquad (1,0,1,1).
\end{equation}
If $\sigma$ generates $C_2$, the inclusion of the constant system
$k\to k[C_2]$ sends $1$ to $1+\sigma$. It induces an isomorphism
in degree three. In terms of the double cover this map is pullback.
Consider the incidence space
\[
                  Z=\{(x,v):x\in\OO_{\rm reg},\quad\omega(xv,v)=1\}.
\]
Over $V\setminus0$ the projection is locally trivial by homogeneity. At $v=f$, $xf$ ranges over $e+f^\perp$, with the unipotent radical of the line stabilizer of $f$ acting simply transitively on this affine space. This follows also by extending the pair $(xf,f)$ using the identity on $f^\perp/\mathbb C f$. Taking $xf=e$ is precisely the Slodowy condition $[x-a,a^-]=0$. The fibre is therefore $\mathbb C^3\times R$ and the base has the homotopy type of $S^7$. Thus restriction to $R$ identifies cohomology through degree three.

Over the regular orbit, $Z$ is the associated bundle for the stabilizer $C_2\times U_0$ with $U_0$ unipotent. The equation on $v$ is a rank-three quadric of value one times an affine line. Dropping $U_0$ from the quotient changes only a contractible fibre. Polar decomposition and equivariant retraction of the affine quadric to a real sphere give
\[
                 Z\simeq(\mathrm{Sp}(2)\times S^2)/\{\pm 1\},
\]
where $\mathrm{Sp}(2)$ denotes the compact group and the action on the sphere is antipodal. The two coefficient systems correspond to this space and its double cover. Project to $\mathbb RP^2$ and $S^2$, respectively. The fibre $\mathrm{Sp}(2)$ has no cohomology in degrees one and two and a single generator in degree three. In the Serre spectral sequence the monodromy on the cohomology
of the fibre is trivial, since multiplication by $-1$ is homotopic
to the identity in the connected group $\mathrm{Sp}(2)$. The
bases have real dimension two. In total degrees at most three,
the bottom row therefore gives the cohomology of the base and
the only other term is $E_2^{0,3}=k$. No differential hits or
leaves this term. This gives \eqref{coh}, and restriction to a
fibre identifies both degree-three groups with
$H^3(\mathrm{Sp}(2);k)$. The covering map identifies the fibres.

\subsection{The integral multiplier on the link}
At a subregular point the normal link is $\Lambda=S^3/C_4$. We claim
\begin{equation}\label{link}
    H^3(R;k)\longrightarrow H^3(\Lambda;k)\text{ is zero},\qquad
    \pi_1(\Lambda)\longrightarrow \pi_1(\OO_{\rm reg})=C_2\text{ is onto}.
\end{equation}
Transversality lets us compute the restriction from the regular orbit on the usual subregular slice inside the whole nilcone. Take local product coordinates $(u,\nu)\mapsto\operatorname{Ad}(g(u))(y+\nu)$ with $u$ along the subregular orbit and $\nu$ in a normal slice. In $X$ one can fix the two coordinates along $Y$, obtaining a graph $u=u(\nu)$ by transversality. On the link, the factor $g(u(\nu))$ contracts to the identity in a small group neighbourhood. The two link maps into the regular orbit are therefore homotopic. Use $V=W\oplus W$ with $W$ of dimension two and symmetric form with off-diagonal entries one and diagonal entries zero, pairing the two copies by this form to give the symplectic form. For the subregular element with upper right block $I$ and remaining blocks zero, the nilpotent slice is
\[
 x=\begin{pmatrix}A&I\\B&A\end{pmatrix},\qquad
 A=\operatorname{diag}(t,-t),\qquad B=\begin{pmatrix}-t^2&u\\ v&-t^2\end{pmatrix},
 \qquad uv=4t^4 .
\]
The skew-adjoint and self-adjoint conditions on $A,B$ give the ambient slice, and the two nilpotency equations are the trace of the square and the determinant.

Write $u=2b^4,v=2c^4,t=bc$ and let the generator act by $(ib,-ic)$. On $S^3$ the resulting map to the regular orbit is equivariant for the circle of weights $(1,-1)$ acting on the target through
\[
 \rho(\lambda)=\operatorname{diag}(\lambda^2,\lambda^{-2},\lambda^2,\lambda^{-2}).
\]
Since $\rho(i)=-I$, a generator loop on the link maps to the nontrivial class in the regular orbit.

There is a compact-group equivariant homotopy equivalence from the regular orbit to $\mathrm{Sp}(2)/C_2$. To obtain it, write $G_0=\mathrm{Sp}_4(\mathbb C)$, $K_c=\mathrm{Sp}(2)$. The principal $U_0$ bundle $G_0/C_2\to G_0/(C_2\times U_0)$ has a $K_c$-equivariant section. The $K_c/C_2$ actions on these spaces are free since compact and unipotent subgroups intersect trivially. The bundle on their quotients admits a section by contractibility of $U_0$. Its pullback recovers the original bundle by freeness, giving the equivariant section. Then apply polar decomposition. Lift the composite from $S^3$ to a map $g:S^3\to K_c$. The lift is still circle-equivariant by connectedness of the circle.

In the Borel fibration for left translation on $K_c$, the degree-three integral generator transgresses to $c_2$ up to sign. This normalization follows by restriction to the standard $\mathrm{Sp}(1)$, using $K_c/\mathrm{Sp}(1)=S^7$ and the Euler class of the quaternionic line. Write $q$ for the integral generator in $H^2(BS^1)$. On the target the transgression is $\rho^*c_2=-8q^2$, whereas for the source it is the sphere Euler class $-q^2$. In fact the four Chern roots on the target are
$2q,-2q,2q,-2q$. If the pullback of the degree-three generator
is $m$ times the sphere generator, naturality of transgression
gives $m(-q^2)=\pm8q^2$. Hence $|m|=8$.

Moreover $H^3(K_c/C_2;\mathbb Z)\to H^3(K_c;\mathbb Z)$ is surjective. In the Borel sequence for the central subgroup the only possible transgression is $\binom42 r^2=0$, where $2r=0$ and $r$ is the first Chern class of the nontrivial character. Choose a class $\alpha$ on the regular orbit pulling back to a generator on $K_c$. It generates $H^3(R;k)$ after restriction and reduction since it does so on the $K_c$ fibre in the computation of \eqref{coh}. Its pullback to $\Lambda$ has integral multiplier $\pm8/4=\pm2$ by the degree of $S^3\to \Lambda$. This proves \eqref{link}.

\subsection{Two truncations}

Set $K_M=\tau_{\le1}Rj_* M$ and $B^i_M=\mathbb H^i(Y,(\tau_{\ge2}Rj_*M)|_Y)$.
The stalks of $R^2j_*M$ along $Y$ have dimension one for both coefficients and the map on them from constants is an isomorphism. This is pullback to the double cover of $\Lambda$ by \eqref{link}. In degree two the map is restriction from $C_4$ to $C_2$ on group cohomology, which takes the reduction of the first Chern class of a faithful character to a generator. These rank-one systems are defined over $\mathbb F_2$ and hence constant. Thus $\dim B^2_M=1$.

By successive middle truncations and Slodowy contraction the required stalk Euler number is the Euler sum in degrees zero through three of $\mathbb H^*(X^*,K_M)$. Write $A^i_M=\mathbb H^i(X^*,K_M)$. Since the upper truncation
is supported on $Y$ and starts in degree two, the map
$A^i_M\to H^i(R;M)$ is an isomorphism for $i=0,1$. The remaining
terms needed in the alternating sum form the exact sequence
\[
 0\longrightarrow A^2_M\longrightarrow H^2(R;M)
 \longrightarrow B^2_M\longrightarrow A^3_M
 \longrightarrow H^3(R;M)\xrightarrow{\partial_M}B^3_M .
\]
Taking dimensions up to and including the image of $\partial_M$
gives
\[
       \eu_M=\sum_{i=0}^3(-1)^i\dim H^i(R;M)-1+
            \operatorname{rank}\big(H^3(R;M)\to B^3_M\big).
\]
For the trivial coefficient the regular pair of $\mathrm{Sp}_4$ is cuspidal by \cite[Thm.~7.1]{II}. The minimal orbit is not distinguished, hence $\eu_k=0$ by Lemma~\ref{vanish}. By \eqref{coh} the last rank must be one.

For the upper truncation the low-degree exact sequence
\[
   0\to H^1(Y,R^2j_*M)\to B^3_M\to H^0(Y,R^3j_*M)
\]
is natural in $M$. The image from $H^3(R;k)$ is zero in the last term by \eqref{link}. Its nonzero image in the first term stays nonzero under $k\to k[C_2]$ by the degree-two isomorphism. The source $H^3(R;k[C_2])$ is one-dimensional, so
$\operatorname{rank}\partial_{k[C_2]}=1$. Substituting the
second row of \eqref{coh} gives
\[
       \eu_{k[C_2]}=(1-0+1-1)-1+1=1.
\]
This proves Proposition~\ref{a6}.

\section{Uniqueness and the list in characteristic two}\label{sec:two}

\begin{proof}[Proof of Theorem~\ref{main}]
The reductions of Section~\ref{sec:intro}, Proposition~\ref{surfaces}
and the $A_3$ calculation in Section~\ref{sec:surface} leave only two comparisons. Proposition~\ref{a4} excludes the trivial simple for $S_2$ at $E_8(a_4)$ in odd characteristic. For $S_3$ in characteristic two the only simples are the trivial module and $U$, as is seen by diagonalizing a three-cycle. Proposition~\ref{a6} and Lemma~\ref{vanish} exclude $U$ at $E_8(a_6)$. This proves the assertion.
\end{proof}

\begin{cor}\label{char-two}
For simply connected $F_4,E_7,E_8$ in characteristic two the complete lists of cuspidal pairs have constant coefficients. In types $F_4$ and $E_7$ take every distinguished orbit. In type $E_8$ take every distinguished orbit except $E_8(b_6)$.
\end{cor}
\begin{proof}
All central characters are trivial here. By Propositions~\ref{surfaces}
and~\ref{a6} only constant systems remain, including on $E_8(b_6)$. At $E_8(b_6)$ use also the minimal degeneration to $E_6(a_1)+A_1$. Its underlying Kleinian surface is $A_2$ \cite[Table~13 and p.~54]{FJLS}. The local group of order three has no $H^1$ in characteristic two, so for constants the stalk has Euler number one. This excludes that orbit. The numbers of remaining possibilities are $4,6,10$ respectively, precisely the counts of \cite[Table~1.1]{III}.
\end{proof}

\section{The regular orbit for arbitrary central character}\label{sec:sylow}
A cuspidal datum consists of a Levi subgroup and a cuspidal pair for it, up to $G$-conjugacy. Its induction series consists of the simple quotients of the perverse sheaf induced from that pair. The principal series is the one induced from a maximal torus. Write $W=N_G(T)/T$ for the Weyl group of a maximal torus $T$ and $W_M$ for the Weyl group of a Levi subgroup $M$ containing $T$. We first record an induction multiplicity valid for every cuspidal datum. Denote its Levi by $M$, the cuspidal sheaf by $C_M$,
the induced sheaf by $I_M=\mathbf I_M^G C_M$, and put $H_M=N_G(M)/M$. Here $\mathbf I_M^G$ is the perverse parabolic induction functor of \cite[\S2]{II}. We suppress the choice of parabolic in the notation and use compatible choices in transitivity.

\begin{lemma}\label{multproj}
If $S$ belongs to this induction series and $V$ is its simple
$kH_M$-module, then
\begin{equation}\label{full-induced}
 [I_M:S]=[kH_M:V]=\dim P(V)\in |H_M|_\ell\,\mathbb Z_{>0}.
\end{equation}
Here $P(V)$ is the projective cover of $V$, brackets denote composition
multiplicity and $|H_M|_\ell$ is the order of a Sylow $\ell$-subgroup.
If $\ell\nmid |H_M|$, then $I_M$ is semisimple.
\end{lemma}
\begin{proof}
By \cite[(2.2), Theorem~3.1 and (4.14)]{II} and
\cite[Theorem~1.1 and Lemma~3.3]{III}, after Fourier transform
and restriction to the open stratum of the transformed support, the
two objects give the local systems associated to $kH_M$ and $V$,
tensored with the same distinguished local system. This tensor
construction is exact and takes distinct simple modules to distinct
simple local systems. Restriction to the open stratum is exact in
the category supported on its closure, and the unique simple
extension of each such local system is its IC. This proves the
first equality without using exactness of middle extension.
The second equality follows by applying $\operatorname{Hom}(P(V),-)$
to the regular module, using symmetry of the group algebra and the
splitting-field condition. The projective cover restricts to a free
module on a Sylow $\ell$-subgroup. When the group order is invertible,
the regular module splits as a sum of simples. Middle extension
preserves this direct sum, giving the last assertion, also noted
in \cite[Remark~7.2]{III}.
\end{proof}

Fix a central character $\chi$ of $Z(G)/Z(G)^\circ$. Write $\pairR_G^\chi$
for the simple sheaf of this character on the regular orbit, extended
by IC. The regular component group is $Z(G)/Z(G)^\circ$.
Let $J=L_\chi$ be the minimal Levi of \cite[Prop.~5.1]{III} and
$W_\chi=N_G(J)/J$. A Levi admits $\chi$ precisely when it contains
a conjugate of $J$. For $M\supset J$ put $W_M^\chi=N_M(J)/J$.
The parabolic closure $\operatorname{pc}(\Sigma)$ of a subgroup of a finite
Coxeter group is the smallest parabolic containing it. In the
reflection representation this is the pointwise stabilizer of its
fixed space, or the stabilizer of a generic vector in that space.

\begin{thm}\label{relativeSyl}
Let $\Sigma$ be a Sylow $\ell$-subgroup of $W_\chi$. There is a Levi
$L\supset J$ with $W_L^\chi=\operatorname{pc}(\Sigma)$.
The pair $\pairR_L^\chi$ is cuspidal, and $\pairR_G^\chi$ belongs to its
induction series. In particular
\[
 \pairR_G^\chi\text{ is cuspidal}\quad\Longleftrightarrow\quad
          \operatorname{pc}(\Sigma)=W_\chi .
\]
For any $M\supset J$ and any fixed parabolic with this Levi, the dimension of
$\operatorname{Hom}(\mathbf I_M^G \pairR_M^\chi,\pairR_G^\chi)$ is one if
$\ell\nmid [W_\chi:W_M^\chi]$ and zero otherwise.
\end{thm}

This gives the nontrivial-central-character version of
\cite[Prop.~4.4 and Theorem~4.5]{III} asked for in the discussion of
$E_6$ at two in \cite[\S6.4]{III}.

\begin{proof}[Proof of Theorem~\ref{relativeSyl}]
By \cite[Prop.~5.1, (5.1)]{III} and \cite[\S1.E, Prop.~1.13]{Bon},
$J$ is self-opposed, $W_\chi$ is a Coxeter group, and
\[
             H_M\simeq N_{W_\chi}(W_M^\chi)/W_M^\chi .
\]
The Levis containing $J$ correspond to the parabolics of $W_\chi$,
equivariantly for $N_G(J)$. Fix a parabolic with Levi $J$.
The simple relative reflections are indexed by the omitted simple
roots. For a standard larger Levi the corresponding reflections
generate precisely its relative group, applying the same result
inside that Levi. Any Levi containing $J$ is obtained by this
construction after conjugating by $N_G(J)$, by taking a compatible
parabolic and using \cite[Prop.~1.13(c)]{Bon}. The Levi can be
recovered by centralizing the fixed subspace on the real cocharacters
of $Z(J)^\circ$. Each generating reflection fixes the central
hyperplane of the corresponding rank-one enlargement. Intersecting gives
\[
    (X_*(Z(J)^\circ)_{\mathbb R})^{W_M^\chi}
      = X_*(Z(M)^\circ)_{\mathbb R}.
\]
Consequently containment of the relative parabolics implies the
same containment of Levis. Also $J$
is still minimal for $\chi$ in $M$, since a smaller Levi would
contradict minimality in $G$.

Induction on semisimple rank now proves the series assertion.
For any cuspidal datum inducing a series containing $\pairR_G^\chi$,
the datum itself must be the regular pair $\pairR_M^\chi$. A regular nilpotent belongs to a unique parabolic of the prescribed
type, as it lies in a unique Borel. Projecting to the Levi retains
nonzero components on all its simple roots, giving a regular
nilpotent there. The induction fibre in \cite[(2.5)]{III} is thus
a point with this Levi value. The inducing character is fixed
by the surjection from the centre component group of $G$.
Induction of $\pairR_M^\chi$ has rank one on the regular orbit, so
$[I_M:\pairR_G^\chi]=1$ for such a datum. Lemma~\ref{multproj} forces
$\ell\nmid |H_M|$.

If $P=\operatorname{pc}(\Sigma)$ is proper, its Levi $L$ is proper
and $\Sigma$ is Sylow in $P$ with parabolic closure $P$ there as well.
By induction $\pairR_L^\chi$ is cuspidal. As $P$ contains $\Sigma$, the
quotient $N_{W_\chi}(P)/P$ has order prime to $\ell$.
Lemma~\ref{multproj} gives semisimplicity, so the rank-one
restriction to the regular orbit exhibits $\pairR_G^\chi$ as an actual
summand and hence a quotient of $I_L$.

Conversely suppose some proper $M$ gives the series of $\pairR_G^\chi$.
Conjugate it to contain $J$. For $\Sigma_M$ Sylow in $W_M^\chi$, induction
implies $W_M^\chi=\operatorname{pc}(\Sigma_M)$, since a parabolic
of a parabolic is parabolic in the ambient Coxeter group.
If $\Sigma_M$ were strictly contained in a larger $\ell$-subgroup $\Sigma'$
of $W_\chi$, the normalizer condition in finite $\ell$-groups would
give $N_{\Sigma'}(\Sigma_M)>\Sigma_M$. This normalizer preserves the parabolic closure,
and its intersection with $W_M^\chi$ is $\Sigma_M$. This contradicts
$\ell\nmid |H_M|$. Thus $\Sigma_M$ is Sylow in $W_\chi$, proving the
claim, including the base case $W_\chi=1$.

For the Hom assertion, fix the parabolic with Levi $M$ first and
use compatible parabolics for transitivity. If the index is prime to $\ell$, choose
$\Sigma\subset W_M^\chi$, so $L\subset M$. Induction of $\pairR_L^\chi$
to $M$ is semisimple for the same reason and has just one summand
on the regular orbit. By transitivity and rank one, only this
summand can induce a quotient $\pairR_G^\chi$ in $G$. Conversely any
such quotient comes by transitivity and exactness from the cuspidal
datum for $\pairR_M^\chi$. This datum is therefore conjugate to that
for $\pairR_G^\chi$ by uniqueness of the series. Conjugacy may be taken
in $N_G(J)$ by \cite[Prop.~1.13(d)]{Bon}. Hence $W_M^\chi$ contains
a conjugate of $P$. Finally the Hom space has dimension at most
one by restriction to the regular orbit, as its target is simple.
\end{proof}

\subsection{Splitting on cuspidal inputs}

Adjunction determines the dimension of a Hom space
before we split the Mackey filtration. Equality with the sum of
the dimensions on its graded pieces then supplies sections of the
successive quotient maps.

\begin{prop}\label{splitmak}
Let $C$ be a simple cuspidal sheaf for $L$, and put
$A=\mathbf I_L^G C$, $H=N_G(L)/L$. For a fixed parabolic with Levi $M$,
the Mackey filtrations of \cite[Theorem~2.2 and Remark~2.3]{III}
on either parabolic restriction of $A$ split.
Let $Z_i=g_iLg_i^{-1}\subset M$ run over the $M$-conjugacy classes of
such subgroups. Put
\[
  K_i=N_M(Z_i)/Z_i,\qquad B_i=\mathbf I_{Z_i}^M({}^{g_i}C).
\]
For either restriction the result is isomorphic to
$\bigoplus_i B_i^{\oplus |H|/|K_i|}$. For the right adjoint $R$,
a direct summand $A'$ of $A$ has $RA'$ in
$\operatorname{add}(\bigoplus_i B_i)$, and $\operatorname{Hom}(B_i,RA')$
corresponds to restriction of $\operatorname{Hom}(A,A')$ to $K_i$
(using the transported datum). Here $\operatorname{add}(D)$ denotes the direct summands of finite direct sums of copies of $D$.
\end{prop}

\begin{proof}
All nonzero factors of the filtration come from $g$ with
$gLg^{-1}\subset M$, by cuspidality. By \cite[Lemma~2.1]{III},
over a given $i$ the double cosets are
$M\backslash M g_i N_G(L)/L$, so there are $n_i=|H|/|K_i|$ of
them. They give the same $B_i$ by normalizer invariance
\cite[Prop.~3.1]{III} and independence of the parabolic for
cuspidal induction. The proof from (2.2) to (2.4) of
\cite[Theorem~2.5]{III} shows that
$\operatorname{Hom}(B_i,B_j)=0$ for $i\ne j$.
By adjunction, transitivity and the endomorphism algebra formula
\cite[Theorem~3.1]{II},
\[
 \dim\operatorname{Hom}(B_i,RA)
 =\dim\operatorname{Hom}(\mathbf I_M^G B_i,A)
 =\dim\operatorname{End} A
 =|H|=n_i\dim\operatorname{End} B_i .
\]
The last expression is the sum of the dimensions of Hom from $B_i$
to all the graded factors. By left exactness equality must hold at
every step of the filtration. At a quotient isomorphic to $B_i$
the identity therefore lifts, giving a section. Apply this to every
$i$. Verdier duality applied to the same argument for the dual
cuspidal sheaf gives the assertion for the left adjoint.

The additive closure here includes direct summands. The assertion
for $A'$ follows from \cite[Theorem~4.7]{II} after transporting the
induction datum by $g_i$. Here $nZ_i\mapsto g_i^{-1}ng_i L$
embeds $K_i$ in $H$. A right Hom action is converted to a left action
by $h\cdot f=f\circ h^{-1}$. In particular these Hom spaces as modules
determine the restriction up to isomorphism, by the equivalence
between this additive closure and finitely generated projective
modules over the endomorphism algebra of $\bigoplus_i B_i$ (with
the right action).
\end{proof}

\begin{cor}\label{regres}
In Theorem~\ref{relativeSyl} both parabolic restrictions of
$\pairR_G^\chi$ to $M\supset J$ are isomorphic to
\[
  \begin{cases}
  \pairR_M^\chi,&\ell\nmid[W_\chi:W_M^\chi],\\
  0,&\ell\mid[W_\chi:W_M^\chi].
  \end{cases}
\]
If $M$ contains no conjugate of $J$ they are zero.
\end{cor}
\begin{proof}
Use the cuspidal $L$ of Theorem~\ref{relativeSyl}. Since
$\ell\nmid |H|$, the induced object $A$ is semisimple with
$\pairR_G^\chi$ a summand. Each $|K_i|$ divides $|H|$, so each $B_i$
is also semisimple. Thus both restrictions are semisimple. For
the right adjoint we can read off all summands by adjunction.
A simple object of $M$ with a map from its induction onto
$\pairR_G^\chi$ must meet the regular orbit and have the indicated
central character. Thus only $\pairR_M^\chi$ is possible, and its
multiplicity is the Hom dimension in Theorem~\ref{relativeSyl}.
The left adjoint follows by duality, since replacing $\chi$ by its
inverse does not change $J$. The last assertion also follows
immediately from the empty Mackey filtration.
\end{proof}

In particular for a nilpotent $x$ of $M$ the Euler characteristic
of the stalk of $\pairR_G^\chi$ at $x$ equals that of the displayed
restriction there, by the same contracting cocharacter computation
as in Lemma~\ref{vanish}. For $x$ regular in $M$ this is exactly
the indicator of the prime-to-$\ell$ index condition if $M\supset J$.

\section{Nontrivial central characters at the two bad primes}\label{sec:central}

\subsection{Modular reduction}\label{sec:modred}
Let $(K,\mathbb O,k)$ be a splitting modular system. Thus $\mathbb O$
is a discrete valuation ring with fraction field $K$ of
characteristic zero and residue field $k$ of characteristic $\ell$.
Splitting fields may be compared inside a common overfield by
\cite[Lemma~3.3]{III}. For an ordinary pair $X$ and a modular
pair $Y$ let $P_X^K$ and $P_Y^k$ be the corresponding simple
intersection complexes. Write $d$ for reduction on Grothendieck
groups and put
\[
                 d_{X,Y}=[dP_X^K:P_Y^k].
\]
The numbers are nonnegative. One can take the perverse middle
extension of an integral lattice in the top local system. It has
no torsion subobject, since any such subobject would be supported
on the boundary. Its derived reduction is therefore perverse.
In particular a nonzero $d_{X,Y}$ requires the support of $P_Y^k$
to be contained in that of $P_X^K$. On the open orbit of $X$,
the multiplicities are those of ordinary module reduction.

Write $\mathbf R_M^G$ for right parabolic restriction, adjoint
to $\mathbf I_M^G$. Both functors are exact on perverse sheaves
and commute with reduction on Grothendieck groups. For induction
use \cite[Lemma~2.14, Remark~2.23]{I}, since descent inverts pullback
under an equivalence. For right restriction use hyperbolic
localization to identify it with left restriction for the opposite
parabolic, then apply compatibility with $q_!i^*$
\cite[proof of Proposition~2.1, (2.16)--(2.17)]{I}.

\begin{lemma}[Restriction and decomposition numbers]\label{lem:restriction}
Let $C_M$ be a modular cuspidal sheaf of central character $\chi$
on a Levi $M$, of rank one on its regular orbit and supported
on its closure. Fix a lift $\widetilde\chi$ of the character
and let $\widetilde C_M$ be the ordinary regular sheaf with
that character. Suppose that among ordinary simples of this
character on $M$, only $\widetilde C_M$ has $C_M$ as a constituent
of its reduction, with multiplicity one. Let $P_X^K$ have right
restriction in this ordinary character sector, and put
\[
       r_M(X)=[\mathbf R_M^G P_X^K:\widetilde C_M].
\]
If $P_Y^k$ belongs to the series of $C_M$, then
\begin{equation}\label{restrict-bound}
                    d_{X,Y}\le r_M(X).
\end{equation}
\end{lemma}
\begin{proof}
A quotient $\mathbf I_M^G C_M\twoheadrightarrow P_Y^k$ yields
a nonzero map $C_M\to\mathbf R_M^G P_Y^k$. Thus the multiplicity
of $C_M$ in this restriction is at least one. Exactness, reduction
and the hypothesis on the ordinary simples give
\[
  \sum_{Y'} d_{X,Y'}[\mathbf R_M^G P_{Y'}^k:C_M]
      =[d(\mathbf R_M^G P_X^K):C_M]=r_M(X).
\]
All summands are nonnegative, so retaining the summand at $Y$
gives \eqref{restrict-bound}.
\end{proof}

The hypothesis on the ordinary simples can be checked on the
regular orbit. Its component group is $Z(M)/Z(M)^\circ$ and
there is just one regular system in a fixed ordinary character
sector. Its rank-one lattice reduces to the prescribed character
with multiplicity one. Every other simple in that sector vanishes
on the regular orbit, as does its reduction. In the applications,
the sector of the restriction is fixed by surjectivity of
$Z(G)/Z(G)^\circ\to Z(M)/Z(M)^\circ$
\cite[\S5.1, before Proposition~5.1]{III}.

\subsection{The two nontrivial character cases}
\begin{thm}\label{central-cusps}
Fix a nontrivial central character $\chi$ of a simply connected group of
the indicated type.  In the notation of \cite{III} the complete lists
of cuspidal pairs with this central character are
\[
\begin{array}{c|l}
(E_6,2)&(E_6,\chi),\ (E_6(a_3),1\times\chi)\\
(E_7,3)&(E_7,\chi),\ (E_7(a_2),\chi),\ (E_7(a_5),\varepsilon\times\chi).
\end{array}
\]
\end{thm}

\begin{proof}[Proof of Theorem~\ref{central-cusps}]
The central character lifts uniquely in both cases because its
source has order prime to $\ell$. For each proper cuspidal datum
of this character in \cite[Tables~A.8 and A.15]{III}, use the notation
$M,C_M,I_M,H_M$ of Section~\ref{sec:sylow}. In the $A_2+3A_1$
row of \cite[Table~A.15]{III} the exponent two in
$[3]\times[2]^2$ is a misprint for three. The Levi modulo its
connected centre has one $\mathrm{PGL}_3$ factor and a central
quotient of $\mathrm{SL}_2^3$ by \cite[\S6.3]{III}. The distinguished
orbit must be regular in each of these type $A$ factors, giving
$[3]\times[2]^3$. Thus all the $C_M$ in question have rank one
on the regular orbit.

In type $E_6$ the minimal relative Weyl group $W_\chi$ is
$W(G_2)$, and in type $E_7$ it is $W(F_4)$. No proper parabolic
contains the relevant Sylow subgroup. In the former case its order
is four and a maximal parabolic has order two. In the latter the
Sylow subgroup has order nine and the maximal parabolics have
orders $48$ or $12$. Thus the regular pair is cuspidal in both cases
by Theorem~\ref{relativeSyl}.
This proves the assertion in type $E_6$ by the count and the known
cuspidal reduction in \cite[Table A.8]{III}.

Now take $G$ of type $E_7$. Write $\pairR,\pairB,\pairA$ for the pairs on the
regular orbit, $E_7(a_1)$ and $E_7(a_2)$, respectively. The only pairs of our character whose
orbit closures contain $E_7(a_2)$ are $\pairR,\pairB,\pairA$. Moreover
\begin{equation}\label{d6-zero}
 d_{\pairB,\pairA}=0 .
\end{equation}
In fact the transverse surface at $\smash{E_7(a_2)}$ in the closure
of $E_7(a_1)$ is of type $D_6$ \cite[\S5.6.2]{FJLS}.  The local
group has order $16$. Its invariants have the same dimension in
both characteristics by averaging, and $H^1$ vanishes in both.
The IC stalk Euler numbers thus coincide.  As this degeneration is
minimal and the top system reduces simply, their difference is
$d_{\pairB,\pairA}$.

Let $J=(3A_1)''$ be the minimal Levi of our character. The
possible proper inducing Levis are $J$, $M_1=A_2+3A_1$ and
$M_2=(A_5)''$. Their centre component groups have order two
by \cite[\S6.3]{III}. In each case the ordinary regular line
of the nontrivial character reduces simply on the regular orbit.
All other ordinary pairs of that character have smaller support.
This verifies the reduction hypothesis of Lemma~\ref{lem:restriction}
for all three Levis.

In characteristic zero the $\chi$-sector for $M$ is semisimple and
consists of the series from $J$, with group $W_M^\chi=N_M(J)/J$.
For $J$ it has just one simple and is semisimple by restriction to
the regular orbit, since the component group has order two. Every object in this sector has neither subobjects nor quotients on
the boundary, so is the middle extension of its restriction. For
each $M_i$ there are three ordinary pairs, corresponding to the
partitions of $3$ on the $A_2$ factor or the three even-part
partitions of $6$ on $A_5$, respectively
\cite[\S6.3]{III}. The relative group $W_{M_i}^\chi$ is a parabolic
$S_3$ of $W(F_4)$ \cite[Proposition 5.1 and \S5.1]{III}. These
three pairs exhaust the ordinary series from $J$. Induction of its
cuspidal sheaf is projective by exact adjunction, and semisimple by
the Fourier description in \cite[(2.2)]{II}. Hence all three simples
are projective in this sector. Thus $r_M(X)$ is also the ordinary
multiplicity of $P_X^K$ in induction of the ordinary regular pair
from $M$. In particular $r_M(\pairR)=1$ by rank one on the regular orbit.

Assume $P_{\pairA}^k$ is in a proper series. In that case
$d_{\pairR,\pairA}\le1$ by Lemma~\ref{lem:restriction}. In the series of $J$,
ordinary induction reduces to $I_J$ since the source reduces
simply. The ordinary multiplicities of $\pairR,\pairA$ there are $1,4$,
the dimensions of the corresponding $W(F_4)$ representations
\cite[Table 5.2]{III}. Hence by \eqref{d6-zero}
\[
 [I_J:P_{\pairA}^k]=4+d_{\pairR,\pairA}\le5<9=|W(F_4)|_3.
\]

For $M=M_i$, take in its ordinary $\chi$-sector the virtual class
$D_M$ corresponding to
$\mathbf1+\operatorname{sgn}-\operatorname{std}$ of $W_M^\chi=S_3$.
The regular ordinary pair corresponds
to a one-dimensional representation by rank one on the regular
orbit in induction from $J$. Thus its coefficient in $D_M$ is one.
The other two modular pairs belong to the minimal series and have
coefficient zero by \cite[Proposition 5.4]{III}, since this virtual
character vanishes on the $3$-regular elements. Thus $dD_M=[C_M]$.
By \cite[Theorem 4.5 and (2.2)]{II}, ordinary induction in this
series is induction of $W_M^\chi$-representations. Hence the coefficient
of any ordinary $P_X^K$ of the minimal series in the induction of
$D_M$ is
\[
 \left\langle\operatorname{Res}^{W(F_4)}_{W_M^\chi}\rho_X,
 \mathbf1+\operatorname{sgn}-\operatorname{std}\right\rangle
 =\rho_X(c_M)
\]
where $c_M$ is a three-cycle in $W_M^\chi$ and $\rho_X$ is the ordinary
relative Weyl group character. For $\pairR,\pairA$ these values are both one.
The character $\rho_{\pairR}$ is linear, and $\rho_{\pairA}$ is the reflection
representation up to sign \cite[Table 5.2]{III}. The three-cycle
fixes a plane and has trace $-1$ on its complement.
The correction of the correspondence in
\cite[Lemma~6.2]{GeckHetz}
does not involve these two rows.
Reducing and using \eqref{d6-zero} gives
\[
 [I_M:P_{\pairA}^k]=1+d_{\pairR,\pairA}\le2<3=|W(G_2)|_3 .
\]
This contradicts \eqref{full-induced} for every possible proper
series. Thus $P_{\pairA}^k$ is cuspidal. The known reduction on $E_7(a_5)$
and the count in \cite[Table A.15]{III} complete the proof.
\end{proof}

\section{Class functions of the stalks}

The elliptic character test below also applies when reduction in
a proper Levi fails to be injective. We work with
complexified Grothendieck groups, identifying roots of unity in the
usual Brauer character convention. We denote an ordinary Springer
character by $\rho_X$, in the convention taking the regular orbit
with trivial coefficients to the trivial representation. The convention
using Fourier transform differs by a simultaneous sign twist
\cite[\S5.2]{III}.

\begin{lemma}\label{elliptic}
Suppose that $G$ has positive semisimple rank. Let $S$ be a modular cuspidal simple perverse sheaf. It has a virtual ordinary lift
$C=\sum c_X[P_X^K]$ supported on the same orbit closure, with
\[
 \Theta=\sum_{X\ {\rm in\ the\ ordinary\ principal\ series}}
                    c_X\rho_X
\]
supported on the elliptic conjugacy classes of $W$ of order divisible
by $\ell$. When the top system is a sign or trivial character of a
symmetric group and $\ell$ is odd, the top coefficient is one for
the same ordinary character and zero for all other top systems.
\end{lemma}
\begin{proof}
Identify the two Grothendieck groups with the direct sums over orbits
of class functions, respectively Brauer class functions, on their
component groups. The map is given by the alternating character of
the stalk. Its matrix is triangular in the IC bases with invertible
character-table blocks on the diagonal. Reduction is restriction to
$\ell$-regular classes, those of order prime to $\ell$. If $f$ is the stalk function of $S$ define
the stalk function of $C$ by
\[
                         g\longmapsto f(g_{\ell'}),
\]
where $g_{\ell'}$ is the prime-to-$\ell$ part. This proves the support
and leading coefficient statements.

For $x$ in a Levi $M$, parabolic restriction on ordinary stalk
functions is pullback along $A_M(x)\to A_G(x)$. To see this take
a finite order representative $h\in M_x$ of a component. One exists
by taking a semisimple part and using density of torsion in the
diagonalizable group it generates. Compute the alternating trace of
$h$ in compact supports on $x+\mathfrak u$. It is the Euler integral
of the stalk traces over $x+\mathfrak u^h$. On a finite
invariant stratification followed by an equivariant triangulation
one may subdivide so that simplices stabilized by $h$ are fixed
pointwise. Other simplex orbits have zero trace. A defining
cocharacter of the parabolic commutes with $h$, so the argument
of Lemma~\ref{vanish} leaves just the stalk trace at $x$.
The same formula for Brauer characters follows by reduction from
ordinary virtual classes, since reduction is surjective here.
The central character of the lift is the prime-to-$\ell$ lift
of the central character of $S$ by the same formula on stalks.
In particular a nontrivial central character gives zero
principal projection.
Prime-to-$\ell$ parts commute with every homomorphism. Hence all
proper parabolic restrictions of $C$ vanish.

The ordinary Springer projection is exact by projectivity of the
Springer sheaf, and intertwines parabolic restrictions with
restrictions to parabolic subgroups by \cite[Theorem 4.7]{II}.
The nonelliptic elements are exactly the conjugates of elements of
proper parabolic subgroups, by taking stabilizers of nonzero real
vectors. On the other hand $\Theta$ vanishes on $\ell$-regular
elements by \cite[Propositions 5.4 and 5.6]{III}, since the
reduction of $C$ is a cuspidal simple outside the principal series.
Both vanishings are unaffected by the sign convention.
\end{proof}

Let $\mathcal C_\ell$ be the set of elliptic conjugacy classes
in $W$ whose elements have order divisible by $\ell$. For an ordinary
principal-series pair $X$, character orthogonality now reads
\[
 c_X=\sum_{[w]\in\mathcal C_\ell}
       \frac{\Theta(w)\,\overline{\rho_X(w)}}{|C_W(w)|}.
\]
In particular a linear relation among restricted rows gives the
conjugate relation on their coefficients. The row identities below
have rational coefficients. If an orbit lies outside the support
of the lift, every coefficient belonging to it is zero. This is how
a relation between two different orbits can exclude one of them.
In using the converse calculation, induction of $\Theta$ from a
Levi gives the principal-series coefficients of induction of $C$.
This follows by ordinary Springer compatibility with induction. In the
application below the source is entirely principal, so transitivity
and the ordinary relative Weyl group restriction theorem suffice.

\subsection{Ordinary character calculations}\label{charcalc}
Number the simple reflections as in Bourbaki. The indices of
ordinary $W(E_8)$ characters below are the one-based row numbers
in the GAP3/CHEVIE tables \cite{CHEVIE} used in
Section~\ref{sec:computations}. Here $\phi_{d,b}$ has degree $d$ and first occurs in degree $b$ of the symmetric algebra of the reflection representation. All the indicated labels are unambiguous.
\begin{center}\small
\begin{tabular}{@{}rl@{\qquad}rl@{\qquad}rl@{\qquad}rl@{\qquad}rl@{}}
\toprule
$i$&$\rho_i$&$i$&$\rho_i$&$i$&$\rho_i$&$i$&$\rho_i$&$i$&$\rho_i$\\\midrule
1&$\phi_{1,0}$&13&$\phi_{175,12}$&29&$\phi_{700,6}$&68&$\phi_{8,1}$&79&$\phi_{448,9}$\\
3&$\phi_{28,8}$&15&$\phi_{210,4}$&40&$\phi_{1344,8}$&70&$\phi_{56,19}$&81&$\phi_{560,5}$\\
5&$\phi_{35,2}$&18&$\phi_{300,8}$&43&$\phi_{1400,8}$&72&$\phi_{112,3}$&84&$\phi_{840,13}$\\
8&$\phi_{50,8}$&20&$\phi_{350,14}$&45&$\phi_{1575,10}$&74&$\phi_{160,7}$&86&$\phi_{1008,9}$\\
10&$\phi_{84,4}$&24&$\phi_{567,6}$&51&$\phi_{2240,10}$&77&$\phi_{400,7}$&93&$\phi_{1400,7}$\\
\bottomrule
\end{tabular}
\end{center}
For each conjugacy class take a representative $w$. For the reflection representation $\mathfrak h$ compute
\[
 D(w)=\sum_{j=0}^{\dim \mathfrak h}(-1)^j\operatorname{tr}
   (w\mid\textstyle\bigwedge^j \mathfrak h)=\det(1-w\mid \mathfrak h).
\]
Keep the column precisely when $D(w)\ne0$ and $\ell$ divides the order of $w$. In type $E_8$ this selects seven columns at five and twenty at three. In type $E_6$ it selects five columns at three. For example, the
twenty columns of $W(E_8)$ at three, in Carter notation, are
\[
\begin{array}{lllll}
 D_4+4A_1 & 4A_2 & E_8(a_8)& E_7(a_4)+A_1 & 2D_4\\
 E_6(a_2)+A_2 & E_8(a_3)& A_5+A_2+A_1 &D_8(a_1)& E_7+A_1\\
 A_8 & E_8(a_4)& D_5(a_1)+A_3& E_6+A_2 & E_8(a_7)\\
 E_7(a_2)+A_1 &E_8(a_1)&D_8(a_2)&E_8(a_5)&E_8 .
\end{array}
\]
The labels in this display refer to Weyl group conjugacy classes.
For each character identity below we subtract the right side from
the left side column by column in the ordinary character table.
No choice of an ordering on the other columns is needed.

For branching to a parabolic subgroup $W_M$, use the inclusion $\iota:W_M\hookrightarrow W$ of the stated simple generators. For each class of $W_M$ identify the class in $W$ of the same word in the simple generators. The multiplicity of the character $\tau$ of $W_M$ in the restriction of $\rho_i$ is
\[
     \sum_{[u]\subset W_M}
         \frac{\rho_i(\iota u)\,\overline{\tau(u)}}{|C_{W_M}(u)|},
\]
where $C_{W_M}(u)$ is the centralizer of $u$. In particular taking $\tau=1$ gives the dimension of the space of $W_M$-invariants. The orbit and local system are read from the ordinary Springer correspondence in the convention of Lemma~\ref{elliptic}. The numerical inputs are ordinary character tables and the ordinary
Springer series, as tabulated in CHEVIE \cite{CHEVIE}.

\section{Two applications of the multiplicity and character tests}

\begin{cor}\label{reflection-subreg}
The subregular pair with constant coefficients is cuspidal for
$(F_4,3)$ and $(E_8,5)$. In particular the cuspidal pairs for
$(F_4,3)$ are the regular and subregular pairs with constant
coefficients and the sign pair on $F_4(a_3)$.
\end{cor}
\begin{proof}
Write $\ell=3,5$ respectively, so the rank is $2\ell-2$.
By \cite[Tables A.5 and A.22]{III}, the only proper cuspidal data
come from the torus and Levi subgroups of type $A_{\ell-1}$.
Write $\pairT$ for the subregular constant pair and $\pairR$ for the regular
one. If $P_{\pairT}^k$ belongs to any proper series, then
$d_{\pairR,\pairT}\le1$ by Lemma~\ref{lem:restriction}. For the torus
there is only the constant system. On $A_{\ell-1}$ the regular
component group is trivial since the ambient group has trivial
centre. Only the ordinary constant system on the regular orbit
can contribute to $C_M$ under reduction, with multiplicity one.
In either case $r_M(\pairR)=1$ by ordinary Springer restriction of
the trivial Weyl group character. By the ordinary Springer correspondence $\pairT$ corresponds to
the reflection representation in the regular-to-trivial convention.
Thus its modular multiplicity in full induction from the torus is
$2\ell-2+d_{\pairR,\pairT}<\ell^2$, which rules out this series by
\eqref{full-induced}.

For $M$ of type $A_{\ell-1}$ the virtual lift of its regular modular
cuspidal sheaf is $\sum_j(-1)^j\wedge^j\mathrm{refl}$ for $S_\ell$.
In fact the character is $\det(1-w)$ on the reflection space,
hence is $\ell$ on $\ell$-cycles and zero elsewhere. Its ordinary
regular-pair coefficient is one, and by \cite[Proposition 5.4]{III}
it has no minimal-series factors after reduction. The only pair
outside that series is the regular pair. The same induction argument
as above gives the multiplicity of $P_{\pairT}^k$ as the trace of an
$\ell$-cycle on the ambient reflection representation plus $d_{\pairR,\pairT}$,
namely $\ell-2+d_{\pairR,\pairT}<\ell$. Both relative groups $W(G_2)$ and
$S_5\times S_2$ have order divisible by the respective prime,
contradicting \eqref{full-induced}. The known pairs and count in
\cite[Table A.5]{III} finish type $F_4$.
\end{proof}
\begin{cor}\label{eightfive}
For $(E_8,5)$ the complete list consists of the regular and
subregular pairs with constant coefficients and the sign pairs
on $E_8(a_3)$, $E_8(b_5)$ and $E_8(a_7)$.
\end{cor}
\begin{proof}
Take the lift of Lemma~\ref{elliptic}. Its principal character
is supported on the seven elliptic
classes of order divisible by five. Denote by $v_X$ the ordinary
Springer row restricted to these classes, and write $u=v_{\pairA}$ for
the row of $\pairA=E_8(a_2)$. The needed character identities are
\[
\begin{array}{c|l|c}
\text{orbit}&\text{character indices}&\text{restricted rows}\\\hline
 E_8(a_2)&5&u\\
 E_8(a_4)&74,15&-u,u\\
 E_8(b_4)&8,81&0,-u\\
 E_8(a_5)&18,29&0,0\\
 E_8(a_6)&20,45,43&0,0,0\\
 E_8(b_6)&84,13,51&u,0,-u
\end{array}
\]
Here $u=(5,0,0,0,-1,0,0)$ for the classes $D_6+2A_1$, $2A_4$,
$E_8(a_6)$, $E_8(a_2)$, $D_8(a_2)$, $E_8(a_5)$ and $E_8$. These are precisely the classes selected by the determinant test in Section~\ref{charcalc} at five. All systems on the last five
orbits occur in the ordinary Springer correspondence.

If the top orbit of $C$ were any of those five, its coefficient at
$\pairA$ would vanish by support. Thus all top coefficients would vanish,
which is impossible.

Suppose instead that the top is $\pairA$. The identity between rows 5
and 15 forces $c_{(E_8(a_4),1)}=1$, where $1$ means the trivial
local system. Between these two orbits there is just $E_8(a_3)$.
The transverse surface at this intermediate orbit under $\pairA$ has
type $C_6$, i.e.\ underlying type $D_7$
\cite[Table~11]{FJLS}. For constants its punctured link has no
$H^1$ even in characteristic five, since the binary dihedral group
has abelianization of order four. Thus both decomposition numbers
from $\pairA$ to the intermediate orbit vanish by the argument of
\eqref{d6-zero}. Both lift coefficients there vanish as well.
Since the component groups on the interval have order prime to
five, comparison in the reduction of $C$ at $(E_8(a_4),1)$ now gives
\[
        0=d_{\pairA,(E_8(a_4),1)}+1,
\]
contrary to nonnegativity. The five remaining orbits are forced
by the count in \cite[Table~A.22]{III}, Theorem~\ref{main}
and Proposition~\ref{surfaces}.
\end{proof}

\section{The cuspidal pairs of \texorpdfstring{$E_8$}{E8} at three}
\begin{thm}\label{eightthree}
The eight pairs are the constant systems on $E_8,E_8(a_1),E_8(a_2)$
and the sign systems on
\[
 E_8(a_3),\quad E_8(a_4),\quad E_8(a_5),\quad
 E_8(b_6),\quad E_8(a_7).
\]
\end{thm}
\begin{proof}[Proof of Theorem~\ref{eightthree}]
We exclude three orbits. Write $v_i$ for row $i$ in the CHEVIE
numbering of Section~\ref{charcalc}, restricted to its twenty
elliptic classes of order divisible by three in the displayed order. Use the orbit order in \cite[p.~54]{FJLS} throughout.

\paragraph{Two exclusions by character rows.}
We have
\begin{align}\label{eq:first20}
 v_{20}+v_{45}&=-v_1-v_{10}+v_{15}+v_{24}-v_{70}-v_{79},\\
 \label{eq:second20}v_{70}+v_{86}&=-v_1-v_5-v_8-2v_{10}-v_{18}-v_{20}
                  +v_{24}-v_{29}-v_{40}+v_{43}-v_{74}.
\end{align}
Rows $20,45,43$ on $a_6$ and $70,86,93$ on $b_5$ are ordered
sign, standard, trivial. The other rows in these identities are
\[
\begin{array}{c|ccccccccc}
i&1&5&8&10&15&18&24&29&40\\\hline
\OO&E_8&a_2&b_4&E_7&a_4&a_5&E_7(a_1)&a_5&E_7(a_2)
\end{array}
\]
with rows $74,79$ on $a_4,E_6+A_1$ respectively.
If the top of the lift in Lemma~\ref{elliptic} were $a_6$,
the $A_3$ test at $D_7(a_1)$ would force the sign system:
the trivial system gives a nonzero stalk Euler number.
The left side of the first relation then pairs to one and
every right-side term to zero by support.

For top $b_5$, the $A_1$ test forces sign. The only terms on
the right in its closure lie on $E_7(a_2)$ and $a_6$. Both
are minimal degenerations, of transverse types $A_1$ and
$(G_2)$, the latter having normalization of type $D_4$
\cite[Tables~9,11]{FJLS}. The latter slice is unibranch and
smooth off the origin, so normalization does not change its
topology. Both local groups have order prime to three.
In particular the coefficients on these two orbits vanish.
The surface truncation of a rank-one sign system has
only $H^0$, either zero or a line, and integral averaging
identifies the invariants after change of field. The line, if
present, has the same ordinary character as its prime-to-three
lift, since the bottom component group is trivial or $S_3$.
This contradicts the second relation.

\paragraph{A column at a regular Levi orbit.}
Suppose now that the sign system on $b_4$ is cuspidal, the only
possibility on $b_4$ by the $A_1$ test. Let $\pairZ$ be the pair on
the orbit $D_7$ (trivial component group), and write $d_i=d_{i,\pairZ}$
for its column of decomposition numbers. Here $i$ specifies the
ordinary principal pair. The following table gives \emph{every}
ordinary pair with orbit closure containing $\pairZ$.
Write $m_i=\dim(\rho_i^{W(D_7)})$, and $t_i$ for its trace at an
element of type $2A_2$.
\[
\begin{array}{c|rrrrrrrrrrrrr}
i&1&68&5&3&72&10&15&74&8&81&18&29&77\\\hline
\OO&E_8&a_1&a_2&a_3&a_3&E_7&a_4&a_4&b_4&b_4&a_5&a_5&D_7\\
m_i&1&1&1&0&1&1&1&0&1&1&0&1&1\\
t_i&1&2&2&1&4&3&3&-2&5&2&-6&4&10
\end{array}
\]
Rows $8,81$ are sign and trivial. By ordinary Springer restriction,
$m_i$ is the multiplicity of the regular pair on the Levi $D_7$.
By the cocharacter calculation at its regular point, modular
restriction of $P_{\pairZ}^k$ to that Levi has regular multiplicity one.
Exactness and reduction therefore give $0\le d_i\le m_i$.
The rank-one local system on $D_7$ gives $d_{77}=1$. Both $d_{18},d_{29}$ vanish by the $A_1$
surface $a_5>D_7$. Also both decomposition numbers from row $8$
to $a_5$ vanish. The surface $b_4>a_5$ has type $C_3$ with
underlying $D_4$ \cite[Table~11]{FJLS}. Its local group has
order eight. Since $a_5$ is the only orbit strictly between
$b_4$ and $D_7$, cuspidality on $b_4$ forces
\[
                         d_8=m_8=1 .
\]
In the reduction of the ordinary sign pair at $b_4$
no other constituent can contribute to the regular restriction
to $D_7$.

\paragraph{The series of $\pairZ$.}
By \cite[Proposition~2.7, Table A.21]{III}, the inducing Levi
of $\pairZ$ is a torus, $A_2$ or $2A_2$, since it must be contained
up to conjugacy in $D_7$. In particular its connected centre
has dimension at least four. On the Fourier side the image of
the support of a simple of a series in the adjoint quotient
has dimension precisely that of the connected centre of its
Levi. On the open stratum one takes the semisimple part in the
regular locus of the central Lie algebra, modulo a finite group
\cite[(2.2), Theorem~3.1]{II}. Hence no induction of any of
the three cuspidal simples from $E_6$ can contain $P_{\pairZ}^k$ as a
composition factor. The corresponding dimension for $E_6$ is two.

On $2A_2$ the modular regular pair is the reduction of the external
product of the two virtual ordinary classes corresponding to
$\mathbf1+\operatorname{sgn}-\mathrm{std}$ on $S_3$, as in
the preceding multiplicity arguments. Induction of this virtual
class has coefficients $t_i$ by ordinary character induction.
Consequently
\[
 [I_{2A_2}:P_{\pairZ}^k]=\sum_i t_i d_i\ \geq\ 10+5=15.
\]
There is no negative contribution, since $d_{18}=d_{74}=0$.
The same adjoint quotient argument forces $\pairZ$ to belong to
the $2A_2$ series, since the other two possible centre dimensions
are eight and six.

Its relative group is $H=W(G_2)^2\rtimes S_2$. A normal Sylow
three-subgroup has order nine and a complement is
$(C_2^2)^2\rtimes S_2$. Each simple $V$ factors through the
complement and has dimension at most two by restriction to its
abelian subgroup of index two. Its projective cover has dimension
$9\dim V$ because induction of $V$ from the complement is projective
and has simple head $V$ by reciprocity. By \eqref{full-induced}
the multiplicity is therefore $18$, and $\dim V=2$.
By adjunction the restriction of $P_{\pairZ}^k$ to $2A_2$ contains at
least two copies of the cuspidal datum, by
\cite[Proposition~4.6]{II}. Ordinary restriction of the regular
pair has regular multiplicity one. Hence $d_1=0$.

After subtracting the forced terms $10+5$, the remaining total
is three, obtained from a subset of $2,2,4,3,3,2$.
Thus in addition to rows $77,8$ exactly \emph{one} of the rows
$15,10$ has coefficient one. All others vanish.

\paragraph{Testing both possibilities with the same Levi.}
Restrict characters to $W(E_6)$ and evaluate on its elliptic
classes of order divisible by three, in the order
$3A_2,E_6(a_2),A_5+A_1,E_6(a_1),E_6$. The ordinary $E_6$
rows of the regular pair, the subregular pair and the sign and
trivial pairs on $E_6(a_3)$ are
\[
\begin{array}{c|rrrrr}
 r&1&1&1&1&1\\
 s&-3&1&-2&0&-1\\
 h&6&2&2&0&0\\
 u&3&-1&-1&0&1 .
\end{array}
\]
Let $\mathcal E_6$ denote this ordered set of five classes in $W(E_6)$. The restrictions of the $E_8$ rows give
\[
\begin{aligned}
 (\rho_{77}+\rho_8+\rho_{15})|_{\mathcal E_6}
       &=(-6,-2,-2,-3,-4)=-3r-u,\\
 (\rho_{77}+\rho_8+\rho_{10})|_{\mathcal E_6}
       &=(3,-1,8,-3,-3)=-3r-3s+h-3u .
\end{aligned}
\]
If $C$ is the lift of Lemma~\ref{elliptic} for a cuspidal simple
on this $E_6$ Levi, the inner product of the corresponding row sum
with its principal character $\Theta$ is the multiplicity at $\pairZ$
after induction and reduction. This follows from ordinary Frobenius
reciprocity and the column just calculated. The Levi has connected
centre, and every ordinary pair there belongs to its principal
series \cite[\S5.1, Appendix~A.3]{III} (the trivial central character
sector has $25=|\operatorname{Irr}W(E_6)|$ pairs). Since $\Theta$ is supported on
the five indicated classes, we can use the right sides directly,
with the ordinary character inner product on the full group.
The actual candidate sum must pair to zero for every such $C$.

The second sum pairs to one for the cuspidal sign pair on
$E_6(a_3)$. For the first sum use the regular cuspidal pair on
$E_6$. Its coefficient at $r$ is one. Its coefficient at $u$ is
at least $-1$, as follows. Strictly between the regular orbit
and $E_6(a_3)$ are just $E_6(a_1)$ and $D_5$. The subregular
coefficient is nonpositive by triangularity. The decomposition
number from $D_5$ to $u$ vanishes by the $C_3$ surface in
\cite[Table~5]{FJLS}, of underlying type $D_4$.

The number from
the regular pair to $u$ is at most one, since $u$ in characteristic
three is noncuspidal by \cite[\S6.4, Table A.9]{III}. All proper
cuspidal data there are regular with trivial coefficients, and
ordinary restriction of the regular pair to any such Levi has
regular multiplicity one. The possible proper Levis in
\cite[Table~A.9]{III} are the torus, $A_2$ and $2A_2$.
The $E_6$ Levi here has connected centre, so each of these
Levis does too. Its unique ordinary regular line reduces with
multiplicity one on the regular orbit, and no other orbit can
contribute there. This verifies Lemma~\ref{lem:restriction}.
Comparing at $u$ gives
$0=c_u+d_{r,u}+c_s d_{s,u}$, so $c_u\ge-1$. The first sum therefore pairs to
at most $-2$, also impossible.

This rules out $b_4$. The count in \cite[Table~A.21]{III}
and Theorem~\ref{main} force all eight remaining orbits. Propositions~\ref{surfaces} and~\ref{a4} force their indicated
systems.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{badlist}]
The results cited in Section~\ref{sec:intro} give the $G_2$ rows,
$E_6$ at three and the empty rows. Corollary~\ref{char-two} gives
the entries at two for $F_4,E_7,E_8$. Theorem~\ref{central-cusps}
gives the two nontrivial central character cases.
Corollary~\ref{reflection-subreg} completes $F_4$ at three.
The remaining $E_8$ rows at three and five are
Theorem~\ref{eightthree} and Corollary~\ref{eightfive}, respectively.
\end{proof}

\section{Maximal Levi subgroups at two}\label{largest}

We identify all the series in characteristic two coming from
maximal proper Levis in exceptional groups. Each is a singleton.
We give a second proof of Proposition~\ref{a6} along the way.

\begin{lemma}\label{index-two}
Suppose $L$ is a maximal proper Levi, $C$ is simple cuspidal in
characteristic two and $N_G(L)/L$ has order two. Denote by $Q_C$ the
unique simple in its series. Then restriction of $Q_C$ to $L$ is
$C$, and all restrictions to proper Levis not containing a conjugate
of $L$ vanish. These statements hold for either adjoint and with
transport of the datum for conjugate Levis. Every composition factor
of $\mathbf I_L^G C$ other than the two copies of $Q_C$ is cuspidal.
\end{lemma}
\begin{proof}
By Proposition~\ref{splitmak}, restriction of the induction to $L$
is $C\oplus C$. The other stated restrictions vanish. The unique
simple $k[C_2]$-module is trivial and has projective cover of dimension
two, so $Q_C$ occurs twice by \eqref{full-induced}. Each copy gives
at least one copy of $C$ upon right restriction by adjunction.
For left restriction use the fact that the same simples occur as
subobjects and as quotients of cuspidal induction
\cite[Lemma~2.3]{II}. By exactness the two copies of $Q_C$
exhaust $C\oplus C$. Every other factor restricts to zero on
$L$ and on every other proper Levi, hence is cuspidal.
\end{proof}

\begin{lemma}\label{component}
For $x$ distinguished in $L$ put $T=Z(L)^\circ$. This is a maximal
torus in $G_x^\circ$, and $A_G(x)$ is a quotient of an extension
of a subgroup of $N_G(L)/L$ by $A_L(x)$.
\end{lemma}
\begin{proof}
Since $C_G(T)=L$ and $x$ is distinguished there, the centralizer
of $T$ in $G_x^\circ$ has no larger torus. By conjugacy of maximal
tori of $G_x^\circ$, $N_{G_x}(T)$ meets every component of $G_x$. Moreover
$N_{G_x}(T)/L_x^\circ$ is an extension of a subgroup of
$N_G(L)/L$ by $A_L(x)$, since $C_G(T)=L$. It surjects onto
$A_G(x)$. In particular if both groups in the extension are
$2$-groups, so is $A_G(x)$. If neither has a nontrivial
rank-one character in characteristic two, neither does $A_G(x)$.
\end{proof}

\subsection{Another proof of Proposition~\ref{a6}}\label{sec:a6characters}
We only need one $E_7$ cuspidal pair at two, known independently
by \cite[Remark~6.7]{III}. Proposition~\ref{splitmak} and the multiplicity lemma
likewise do not use Proposition~\ref{a6}.

Write $\pairZ=E_7(a_3)$, $Y=E_6(a_1)+A_1$ in $G=E_8$. In the Levi of
type $E_7$ let $C_5$ be the cuspidal simple on $E_7(a_5)$ with
constant coefficients. Its induction has generic rank one on
$E_8(b_5)$ with trivial system. Write $b$ for the Springer
fibre dimension (half the orbit codimension in the nilcone).
Both these orbits have $b=7$ and parabolic induction of orbits
preserves $b$. In ordinary characteristic the matrix of restriction
multiplicities at these orbits is
\[
\begin{array}{c|ccc}
 E_8(b_5)\downarrow E_7(a_5)&\mathrm{sign}&\mathrm{standard}&\mathrm{trivial}\\\hline
 \mathrm{sign}&1&0&0\\
 \mathrm{standard}&0&1&0\\
 \mathrm{trivial}&0&0&1
\end{array}
\]
where the labels are the three irreducible characters of $S_3$ on each side. Both Levis $E_7,E_6+A_1$
used here have connected centre and only the principal series in
ordinary characteristic, by \cite[Appendix~A]{III}. In $G$ the three
systems displayed exhaust all ordinary systems on $b_5$. By ordinary
induction the trivial system thus occurs once, and $b_5$ must be
the induced orbit by dimension. Under reduction the ordinary IC of
the trivial system on $E_7(a_5)$ gives $C_5$ plus terms supported
on smaller orbits, whose inductions cannot affect this top
multiplicity. Lemma~\ref{index-two} shows that the constant pair
on $b_5$ is cuspidal, since a multiplicity of one cannot accommodate
the two copies of $Q_{C_5}$.

Let $\pairB$ be the ordinary simple on $b_5$ with sign system (row 70).
Its restriction to $E_7$ is the sum of the sign systems on $E_7(a_3)$ and $E_7(a_5)$. For the Levi of type $E_6+A_1$ on nodes $1,\ldots,6,8$ the full restriction is given below. In the second column $0$ and $\mathrm{reg}$ denote the two nilpotent orbits of the $A_1$ factor. Every summand has multiplicity one by the branching formula of Section~\ref{charcalc}.
\[
 \begin{array}{cclc}
 E_6 & A_1 & \text{local system} & b\\ \hline
 E_6(a_1) & 0 & \text{trivial}&2\\
 D_4(a_1) & \mathrm{reg}&\text{sign}&7\\
 E_6(a_3) & 0 & \text{sign}&4\\
 E_6(a_3) & \mathrm{reg}&\text{sign}&3
 \end{array}
\]
Hence the stalk Euler number of $\pairB$ at $\pairZ$
equals one by cocharacter localization in $E_7$. The component groups at $\pairZ$ and $D_7(a_1)$ are $2$-groups
by Lemma~\ref{component}, applied to the Levis $E_7,D_7$.
Here the adjoint Levi factors give component groups $S_2$ and
a $2$-group respectively, and the Levis have connected centre.
In $d\pairB$, no
constituent can have open orbit $E_7(a_2)$ since restriction
to $E_7$ is supported on $\overline{E_7(a_3)}$. Nor can one have
open orbit $\pairZ$. The only simple there in characteristic two
has constant coefficients, and its stalk Euler number on $Y$ is one
by the unibranch surface with normalization $A_4$
\cite[Table~11]{FJLS}. Its restriction to $E_6+A_1$ would be nonzero
at the orbit with $b=1$, impossible by exactness, reduction, and
the indicated supports. Here we use the following elementary point:
a filtration whose entire object is supported on a closed set
has all factors supported there, by exactness of restriction to
the open complement.

The interval from $b_5$ down to $\pairZ$ consists of these two endpoints
and $E_7(a_2),a_6,D_7(a_1)$ \cite[p.~54]{FJLS}. The constant pair
on $D_7(a_1)$, the only simple on it at two, has stalk Euler
number zero on $\pairZ$ by the $A_1$ surface. The top pair in $d\pairB$ has
the same vanishing by its cuspidality proved above.

It remains to identify the contribution on $a_6$. The transverse
surface has normalization $D_4$, with $S_3$ acting by all
permutations of the three leaves \cite[\S1.4.2, Table~11]{FJLS}.
Normalization does not change its topology here. For its link $F$
one has $H^1(F;k)=U$ equivariantly. Take the plumbing
neighbourhood of the exceptional divisor of the minimal resolution.
It retracts onto the tree of spheres. The exact sequence with
boundary identifies $H^1(F;k)$ with the kernel of the intersection
matrix over $k$. The central coordinate is zero and the three leaf
coordinates sum to zero.

The sign system of $\pairB$ has trivial local
monodromy on this link. A character into $\{\pm1\}$ would give
by equivariance under the triple stabilizer an invariant class in $H^1(F;\mathbb F_2)$, which has no invariants.
Thus $H^0$ reduces to the constant line, while $H^1$ is zero
in characteristic zero. Middle truncation at this minimal
degeneration gives exactly $[U]$ as the difference of the reduced
ordinary stalk and the stalk of the modular constant IC, in the
Grothendieck group of $S_3$. This is precisely the top-system
contribution of the composition factors on $a_6$. Taking the Euler
number on $\pairZ$ now gives
\[
              1=\eu((d\pairB)_{\pairZ})=\eu\big(\IC(a_6,U)_{\pairZ}\big).
\]
This proves Proposition~\ref{a6} independently of Section~\ref{sec:a6}.

\subsection{The entire corank-one table}

\begin{thm}\label{maximal}
In characteristic two the following table gives all maximal proper
Levi series for simply connected simple exceptional $G$. The middle
column gives the Bala--Carter label in $G$ of the orbit in the
inducing Levi. An equals sign means that the output is the same
label, with constant system. All unspecified systems are constant.
In the two rows marked $\chi$ put the same nontrivial central
character on both sides. Use $U$ for the nontrivial simple of $S_3$,
also inflated to $S_4$ via its action on the three partitions into
pairs. Write $V$ for the four-dimensional sum-zero module of $S_5$.
\end{thm}

\begin{center}\small
\begin{tabular}{cll}\toprule
$G$&Input orbit(s)&Output pair(s)\\\midrule
$G_2$&$A_1$&$=$\\
     &$\widetilde A_1$&$(G_2(a_1),U)$\\
$F_4$&$B_3,C_3$&$=$\\
     &$C_3(a_1)$&$(F_4(a_3),U)$\\
$E_6$&$D_5,D_5(a_1)$&$E_6,E_6(a_1)$ respectively\\
     &$2A_2+A_1\ (\chi)$&$2A_2+A_1\ (\chi)$\\
     &$A_5\ (\chi)$&$E_6(a_1)\ (\chi)$\\
$E_7$&$D_5+A_1,D_5(a_1)+A_1,D_6,D_6(a_1)$&$=$\\
     &$D_6(a_2)$&$(E_7(a_5),U)$\\
$E_8$&$D_7,D_7(a_1),D_7(a_2)$&$=$\\
     &$E_7,E_7(a_1),E_7(a_4)$&$=$\\
     &$A_7$&$(E_8(b_6),U)$\\
     &$E_7(a_2)$&$(E_8(b_5),U)$\\
     &$E_7(a_3)$&$(E_8(a_6),U)$\\
     &$E_7(a_5)$&$(E_8(a_7),V)$\\\bottomrule
\end{tabular}
\end{center}

\begin{proof}[Proof of Theorem~\ref{maximal}]
The inputs and relative groups are those of \cite[Appendix~A]{III}.
The $G_2$ rows are \cite[\S7.3]{III}. For $E_6$ with trivial central
character the relative group is trivial. Induction is simple by
Lemma~\ref{multproj}. Its support is the induced orbit closure, and
the two input values of $b$ are zero and one. The claimed pairs
follow. For nontrivial $\chi$, the minimal series contains precisely
the pairs on $2A_2,A_5$ by \cite[Table~5.1]{III}. After
Theorem~\ref{central-cusps} only the two indicated outputs remain,
and $A_5$ cannot give $2A_2+A_1$ by \cite[Prop.~2.7]{III}.

In all remaining cases apply Lemma~\ref{index-two}. Denote the
input orbit viewed in $G$ by $X$. The stalk Euler number of $Q_C$
at $X$ is one by restriction, and it vanishes at
points in proper Levis not conjugate to $L$, as well as at points
of $L$ outside the closure of the input orbit there. We need no
vanishing at other distinguished orbits in its boundary in $L$.

Thus if the output orbit is nondistinguished it must equal $X$,
with a rank-one system. To see this, choose a proper Levi containing
a representative of the output. It must be conjugate to $L$, and
the nonzero Euler number there puts the output in $\overline X$.
Conversely the nonzero value at $X$ puts $X$ in the closure of
the output. The rank-one system is trivial in these cases by Lemma~\ref{component}.
For the inputs in $F_4,E_7,E_8$ the component groups in
the inducing Levi are $2$-groups or have quotient $S_3$ by a
$2$-group. This follows from the classical partition descriptions,
the surjection on centre components in \cite[Prop.~5.1]{III},
and the $E_7$ list in \cite[Appendix~A]{III}.

For the following inputs even this possibility is excluded. The
right column is a degeneration of the proposed output $X$ lying
in a different maximal Levi. Each surface has a single branch,
with normalization smooth (type $m$) or Kleinian of odd cyclic
order. Thus the stalk Euler number of the constant IC there would
be one, a contradiction.
\[
\begin{array}{c|c|c|c}
G&X&\text{test orbit}&\text{surface up to normalization}\\\hline
F_4&C_3(a_1)&\widetilde A_2+A_1&m\\
E_7&D_6(a_2)&A_5+A_1&m\\
E_8&A_7&D_7(a_2)&A_2\\
E_8&E_7(a_2)&E_6+A_1&m\\
E_8&E_7(a_3)&E_6(a_1)+A_1&A_4\\
E_8&E_7(a_5)&E_6(a_3)+A_1&m
\end{array}
\]
See \cite[Tables~2,7,10,11 and the diagrams on pp.~51--54]{FJLS}.
For $F_4,E_7$ the only distinguished noncuspidal pair is the one
displayed in the theorem. This uses that the normal Klein four
group acts trivially on every simple $S_4$-module at two. Hence
the other inputs in these groups give their own labels, by
disjointness of series.

In $E_8$ the distinguished noncuspidal pairs are the constant one
on $b_6$, the systems $U$ on $b_5,a_6,b_6$, and two nonconstant
systems on $a_7$. The first is excluded for every input by its
nonzero Euler number at $E_6(a_1)+A_1$. For the rest, use the
following nonzero numbers from the monodromies in Proposition~\ref{surfaces} and the calculation in
Proposition~\ref{a6}.
\[
\begin{array}{c|cccc}
\text{top}&(b_5,U)&(a_6,U)&(b_6,U)&(a_7,V)\\\hline
\text{test orbit}&E_7(a_2)&E_7(a_3)&A_7&E_7(a_5)\\
\text{Euler number}&1&1&1&1 .
\end{array}
\]
The last nonconstant system on $a_7$ gives two at $E_7(a_5)$.
The group $S_5$ has three simple modules by the number of odd-order
classes. The sum-zero module is simple by taking differences
under transpositions, which act with $\operatorname{rank}(s-1)=1$.
Realize $S_5$ as $\mathrm{SL}_2(\mathbb F_4)\rtimes\langle
\mathrm{Fr}\rangle$ on the five projective points. Inducing the
natural two-dimensional module over an algebraic closure gives
the remaining simple since it and its Frobenius twist are
nonisomorphic (compare traces of elements of order five). Frobenius
is a transposition and interchanges the two summands, giving rank
two.

The $A_7$ input therefore gives $(b_6,U)$, since every other
remaining distinguished option has nonzero Euler number somewhere
in the $E_7$ Levi. The $E_7(a_2)$ input
must give $(b_5,U)$ since the other available distinguished
supports do not contain $E_7(a_2)$. The $E_7(a_3)$ input then
gives $(a_6,U)$ for the same reason. The input $E_7(a_5)$ requires
Euler number one there, so gives $(a_7,V)$. For any remaining input
the only unused distinguished option would be the last system on
$a_7$, but its support contains none of those input orbits
\cite[p.~54]{FJLS}. This proves the assertion.
\end{proof}

\paragraph{Scalar extension.}
The uniqueness assertion also holds over any coefficient field for
a fixed central character with values in that field. A simple
module of a finite group becomes a sum of simple modules over the
algebraic closure. In positive characteristic this follows by first
taking the semisimple quotient of the group algebra over the prime
field, which is separable, and then extending scalars. Its radical
before extension is nilpotent and the extended quotient is semisimple.
In characteristic zero one uses Maschke's theorem. Distinct simples
over the original field cannot acquire a common summand since Hom
commutes with scalar extension. Each summand gives a cuspidal pair
over the algebraic closure, by scalar extension of middle extension
and the restriction functors. The fixed scalar character is unchanged,
so Theorem~\ref{main} applies.

\section{Computations}\label{sec:computations}
We use GAP3 with CHEVIE for the character calculations.
The inputs are the ordinary Weyl group character
tables, exterior powers of the reflection representation, class
fusion maps and ordinary Springer labels. All arithmetic is exact.
We use the orbit order of \cite[p.~54]{FJLS}, also checking the
intervals against the closure order in CHEVIE.

\paragraph{Elliptic classes.}
For each of $W(E_8)$ and $W(E_6)$ apply the alternating
exterior-power test of Section~\ref{charcalc} to every column.
Select the seven columns at five and the twenty at three for $E_8$,
and the five at three for $E_6$. At five the thirteen rows for
Corollary~\ref{eightfive} reduce to $0,\pm u$. For the two relations
\eqref{eq:first20} and \eqref{eq:second20}, the sixteen necessary
rows are printed below. The column numbers follow the Carter
classes of Section~\ref{charcalc}, from left to right along
successive rows. The row labels $i$ are those of that section.

\begin{center}\small
\begin{tabular}{r|rrrrrrrrrr}\toprule
$i$ & 1&2&3&4&5&6&7&8&9&10\\\midrule
1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1\\
5 & 14 & 5 & 5 & -1 & 2 & -3 & 1 & 3 & -2 & 2\\
8 & 5 & 5 & 5 & -4 & 5 & -3 & 1 & 0 & 1 & -1\\
10 & 21 & -6 & -6 & 3 & 3 & 2 & -2 & -1 & 1 & 0\\
15 & 39 & -15 & -15 & -6 & 3 & 1 & 1 & -2 & 1 & 0\\
18 & 30 & 30 & 30 & 3 & -6 & 6 & 2 & 3 & 2 & 0\\
20 & 35 & 35 & 35 & -1 & -1 & -5 & -1 & 7 & -1 & -1\\
24 & 81 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0\\
29 & 55 & 10 & 10 & 7 & 4 & 2 & -2 & -1 & -2 & -2\\
40 & 84 & -24 & -24 & -6 & -6 & -8 & 0 & -2 & 0 & 0\\
43 & 50 & 50 & 50 & -4 & 5 & -6 & -2 & 0 & 1 & -1\\
45 & 90 & -45 & -45 & 9 & 0 & 3 & 3 & -3 & 0 & 0\\
70 & -11 & -16 & 16 & -2 & -2 & 0 & 0 & -6 & 0 & 1\\
74 & -34 & -20 & 20 & 2 & 2 & 0 & 0 & -6 & 0 & -1\\
79 & -16 & 16 & -16 & -16 & 2 & 0 & 0 & 0 & 0 & -1\\
86 & -90 & 36 & -36 & -9 & 0 & 0 & 0 & 3 & 0 & 0\\
\bottomrule
\end{tabular}
\end{center}
\begin{center}\small
\begin{tabular}{r|rrrrrrrrrr}\toprule
$i$ & 11&12&13&14&15&16&17&18&19&20\\\midrule
1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1\\
5 & -1 & -1 & -2 & 1 & 1 & 1 & -1 & -1 & 0 & 0\\
8 & -1 & -1 & 1 & 1 & 1 & -2 & -1 & 0 & 0 & 0\\
10 & 0 & 0 & 1 & -2 & -2 & 1 & 0 & 1 & -1 & -1\\
15 & 0 & 0 & 3 & -3 & -3 & 0 & 1 & -1 & 0 & 0\\
18 & 0 & 0 & 2 & 2 & 2 & -1 & 0 & 0 & 0 & 0\\
20 & -1 & -1 & -1 & -1 & -1 & -1 & 1 & 0 & 0 & 0\\
24 & 0 & 0 & -3 & 0 & 0 & 0 & 0 & 1 & 0 & 0\\
29 & 1 & 1 & -1 & 2 & 2 & -1 & 0 & 0 & 0 & 0\\
40 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & -1 & 1 & 1\\
43 & -1 & -1 & 2 & 2 & 2 & 2 & 0 & 0 & 0 & 0\\
45 & 0 & 0 & 2 & -1 & -1 & -1 & -1 & 0 & 0 & 0\\
70 & -1 & 1 & -3 & 0 & 0 & 0 & 0 & -1 & -1 & 1\\
74 & 1 & -1 & 2 & -2 & 2 & 2 & 0 & 1 & 0 & 0\\
79 & 1 & -1 & 0 & 0 & 0 & 0 & 0 & -1 & 1 & -1\\
86 & 0 & 0 & -2 & 2 & -2 & 1 & 0 & 0 & 1 & -1\\
\bottomrule
\end{tabular}
\end{center}

Subtracting the two sides gives zero in each of the forty entries.
An independent summation using the same ordinary character data gives the same result.

\paragraph{Restrictions.}
In the nontrivial character series of $E_7$, the ordinary
relative characters used in Theorem~\ref{central-cusps} have indices
$1,17$ in $W(F_4)$. Their values on the identity and on the two
classes of three-cycles in the two parabolic $S_3$ subgroups are
$(1,1,1)$ and $(4,1,1)$, respectively. This checks the traces also
obtained from the reflection representation.

For $D_7$ take nodes $2,\ldots,8$ of $E_8$. Average the thirteen
characters of the decomposition column over its classes, with weights
the reciprocals of their centralizer orders, and evaluate the same
characters on $2A_2$ to obtain the two rows $m_i,t_i$ in the
proof of Theorem~\ref{eightthree}. On nodes $1,\ldots,6$ the four
$E_6$ rows $r,s,h,u$ have indices $1,4,7,15$. Class fusion gives
the two displayed five-entry restrictions in that proof.
For the other proof of Proposition~\ref{a6}, restrict $70,86,93$
to nodes $1,\ldots,7$ and take inner products with $14,46,50$
in $E_7$, obtaining the identity matrix. The full restriction of
row $70$ has indices $7,14$ there and $7,12,13,14$ on nodes
$1,\ldots,6,8$ for $E_6+A_1$, each with multiplicity one.

\filbreak\par\medskip
{\small\noindent\textbf{Computational materials.} The \href{https://github.com/ContinuumCoder/Exceptional-Cases-in-Geometry-and-Representation-Theory/blob/428476da95445a7a3a45b9d9714ec4524a6e12d1/computations/03/README.md}{computational supplement on GitHub} describes the character calculations on elliptic classes and the restriction tables.\par
\smallskip\noindent\textbf{AI disclosure.} The author made substantial use of OpenAI's GPT-6.3 in developing the mathematical arguments and proofs, writing and testing the code for the computations, and drafting and revising the manuscript.\par
}

\end{document}